\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1.02in,headheight=14pt,headsep=17pt]{geometry}
\usepackage{fancyhdr}
\usepackage[expansion=false]{microtype}
\usepackage[bookmarksnumbered=true]{hyperref}
\hypersetup{hidelinks,pdfauthor={Cetin Hakimoglu-Brown},pdftitle={Three mixed-base Rogers-Ramanujan identities of modulus thirteen}}
\theoremstyle{plain}
\newtheorem*{mainthm}{Main Theorem}
\newtheorem*{theoremone}{Theorem 1}
\newtheorem*{theoremtwo}{Theorem 2}
\newtheorem*{theoremthree}{Theorem 3}
\newtheorem*{gluinglemma}{Gluing Lemma}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}

\newcommand{\stephead}[1]{\par\medskip\noindent\textbf{#1}\par\smallskip}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\ii}{\mathrm i}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\M}{\mathcal M}
\newcommand{\slsh}{\big|_2}
\newcommand{\ul}{\bar\lambda}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\cX}{\mathsf X}
\providecommand{\cY}{\mathsf Y}
\providecommand{\cU}{\mathsf U}
\providecommand{\cV}{\mathsf V}

\title{\large\bfseries Three mixed-base Rogers--Ramanujan identities\\of modulus thirteen}
\author{Cetin Hakimoglu-Brown}
\date{\normalsize December 2026}
\begin{document}
\maketitle
\thispagestyle{empty}
\begin{abstract}
We prove the three mixed-base Rogers--Ramanujan identities of modulus
thirteen conjectured in the author's earlier work on Nahm sums. Each
equates a double sum with bases $q$ and $q^{13}$ to a product over two
residue classes modulo thirteen and their negatives. The proof uses no
$q$-series manipulation on the sum side. A rotation of the shift
equations identifies the zero divisor of a combination of two sums
with that of the corresponding product, so the quotient has a
holomorphic logarithm. At every root of unity a finite cyclic norm
identity and an arithmetic comparison of deformed series in a local
field show that the radial expansion of the quotient is a pure
exponential, with an error whose exponential rate is uniform in the
root of unity. A rigidity theorem for periodic harmonic functions on
the upper half-plane, flat to exponential order along every vertical
ray to a rational point, then forces the quotient to be constant.
\end{abstract}

\section*{Introduction}
For $|q|<1$ put $(a;q)_n=\prod_{k=0}^{n-1}(1-aq^k)$,
$(q)_n=(q;q)_n$, $Q=q^{13}$ and $J(q)=(q;q)_\infty$. Define
\[
 M_{a,b}=\sum_{r,s\ge0}
  \frac{q^{2r^2+13rs+26s^2+ar+bs}}{(q)_r(Q)_s},\qquad
 \begin{aligned}
 H_0&=M_{0,0}+q M_{2,13},\\
 H_1&=M_{0,0}+q^6 M_{7,26},\\
 H_2&=M_{4,13}+q^4 M_{6,26},
 \end{aligned}
\]
where $(Q)_s=(Q;Q)_s$. Let $S_0=\{1,5\}$, $S_1=\{2,3\}$, $S_2=\{4,6\}$.

\begin{mainthm}
For $j=0,1,2$,
\[
 H_j(q)=P_j(q):=
 \prod_{\substack{n\ge1\\n\bmod13\in\pm S_j}}(1-q^n)^{-1}.
\]
\end{mainthm}

These are the three evaluations of \cite[Conjecture 6.1, (6.2)--(6.4)]{hb},
where the series $H_j$ arose as mixed-base Nahm sums with bases $q$
and $q^{13}$. The series and products converge normally on compact
subsets of the unit disk. Cancelling a factorial gives
$M_{n,13}-M_{n+1,13}=q^{n+2}M_{n+4,26}$, and adding the cases $n=2,3$
shows $H_0-H_1=qH_2$. The corresponding product identity
$P_0-P_1=qP_2$ is \cite[(7.2)]{evans}; it also appears as
\cite[(1.4)]{hb}. The third identity therefore follows from the first
two.

Fix a root $\lambda$ of $\lambda^2-\lambda+1=0$ and write
\[
 L_\lambda=H_0-\lambda H_1,\qquad E_\lambda=P_0-\lambda P_1,\qquad
 U_\lambda=L_\lambda/E_\lambda .
\]
It suffices to prove $U_\lambda=1$. Indeed, the coefficients of the
two differences $H_j-P_j$ are real and $\lambda$ is nonreal.
No modularity of a sum side is assumed anywhere in the argument.

\subsection*{Relation to the classical identities}
The Rogers--Ramanujan identities \cite{rogers94,sills} evaluate the
single sums $\sum_n q^{n^2+an}/(q)_n$ as products over residue classes
modulo five. Beyond modulus five the classical identities of this
type already involve a second base. The three Rogers--Selberg
identities of modulus seven \cite{rogers17,selberg} have sum sides
built from $(q^2;q^2)_n$ and products over $(q^2;q^2)_\infty$, and
Bailey's identities of modulus nine \cite{bailey} use $(q^3;q^3)_n$
and $(q^3;q^3)_\infty$; see Slater's list \cite{slater} and the
survey \cite{sills}. The Andrews--Gordon identities \cite{andrews74}
reach every odd modulus $2k+1$ with $k$-fold sums in the single base
$q$. The identities proved here follow the first pattern: modulus
thirteen is reached with two summation variables, with bases $q$ and
$q^{13}$.

Sums of this shape are Nahm sums for symmetrizable matrices, or Nahm
sums with unequal steps, in the terminology of Mizuno \cite{mizuno},
who extended the torsion criterion of Calegari, Garoufalidis and
Zagier to this setting, studied the radial asymptotics of such sums,
and listed modular candidates of ranks two and three found by
numerical search. Wang and Wang \cite{ww1,ww2} proved the modularity
of Mizuno's rank-three candidates of indices $(1,1,2)$ and $(1,2,2)$
by Bailey-pair methods, Cao, Rosengren and Wang \cite{crw} treated
the double sums on Zagier's rank-two list, and Du, Ji, Shen and Xu
\cite{djsx} gave families of every rank with indices $(2,\ldots,2,1)$
and $(1,\ldots,1,2)$. The computer searches of Kanade and Russell
\cite{kr15,kr19} produced conjectural identities of moduli nine and
twelve, many of them since proved by Bringmann, Jennings-Shaffer and
Mahlburg \cite{bjm} and by Rosengren \cite{rosengren}. In all of these
works the proofs run through $q$-series: Bailey pairs, theta-function
and constant-term identities, or reductions to known single sums. The
identities of the present paper were conjectured in \cite{hb} on the
strength of their radial asymptotics, and we know of no proof by
those methods. The argument here instead combines the radial
asymptotics of the sums at every root of unity with a rigidity
theorem, and uses the classical machinery only on the product side.
The modulus enters only through Theorem~2 and the cyclic norm identity
of Section~4; the same method applies to the level-31 identity
conjectured in \cite{t31a}, which will be treated separately.

\subsection*{The obstacle and the strategy}
Matching the expansions of $L_\lambda$ and $E_\lambda$ to every order
along a radius would still leave room for an exponentially small
difference. Our argument passes from a collection of estimates on
radii to a global statement by using the logarithm of the quotient.
To do this we need to know all its zeros and poles, and to control the
rate of decay of the error as the denominator of the radius varies.
The proof has four steps.

\stephead{1. Harmonic rigidity.}
A periodic harmonic function of subpower growth in horizontal mean has
a positive harmonic limit after rescaling near carefully chosen
points, unless it vanishes. We show that the specified expansions at
rational points exclude such a limit (Theorem 1, Section 1).

\stephead{2. A holomorphic logarithm.}
Put $G(\tau)=\log U_\lambda(e^{2\pi\ii\tau})$. To construct this
logarithm we project the shift equations onto an eigenline of a
rotation. Four boundary values identify the entire zero divisor of
$L_\lambda$ with that of $E_\lambda$ (Theorem 2, Section 2). Jensen's
formula and upper bounds on the factorials then give a bound of order
$\log^2(1/y)$ for the horizontal mean of $|\Re G|$ at height $y$.

\stephead{3. The radial series.}
Let $\xi$ have order $L$ and put $N=\operatorname{ord}(\xi^{13})$,
$C=2\pi^2/39$. A finite cyclic problem gives a leading coefficient of
modulus one for $L_\lambda$ at orders prime to six (Section 4).
Introducing two fugacities gives a way to compare series at nearby
roots of unity in a local field (Section 3). This comparison first
forces a pure exponential series at orders $13^a$, then transports it
through arbitrary prime powers away from $13$ (Section 5). A central
feature is that no initial linear coefficient needs to be evaluated.

\stephead{4. The rate and the conclusion.}
In the heat integral, scale each angle by the order of its base. The
two possible leading phases become the same function. After truncating
at order comparable to $1/(LN\epsilon)$ we obtain
\[
 e^{-C/(LN\epsilon)}L_\lambda(\xi e^{-\epsilon})
 =a_\xi e^{-b_\xi\epsilon}
   +O_\xi\!\left(e^{-\delta_0/(LN\epsilon)}\right),
 \qquad |a_\xi|=1,\quad b_\xi\in\Q ,
\]
for some $\delta_0>0$ independent of $\xi$ (Theorem 3, Section 6).
The product has the same exponential scale and leading modulus. The
resulting expansion of $G$ meets the hypotheses of Theorem 1, and its
normalization at $q=0$ gives the identities (Section 7).

\subsection*{Scope}
The proof through Section 7 requires the product identities and
transformation rules of Section 2, the dilogarithm evaluation of
\cite[Theorem 2.2]{hb}, and standard theorems of analysis and
arithmetic. It requires no prior modularity assumption on the $H_j$,
no bound on the degree of a general Nahm point, and no identification
of the individual multipliers at roots of unity. It concerns the
indicated sums of two constituents and does not establish modularity
of each constituent $M_{a,b}$ separately. The construction of
Section 3 is modeled on the balanced products of Garoufalidis,
Scholze, Wheeler and Zagier \cite[\S3.3]{gswz}; Sections 3 and 5 carry
out the argument for the particular mixed bases, shifts and saddle
needed here.

\subsection*{Consequences}
Section 8 inverts the sum vector at the fifth twist and determines the
first exponentially small correction. Appendix A evaluates two signed
sums from the adjoint recurrence. Both are consequences of the Main
Theorem and provide a separate test of the exponential scale; neither
enters its proof.

\section{A rigidity theorem for harmonic functions}
Write $\mathbb H=\{z:\Im z>0\}$. We first isolate the analytic
argument. The width of the exponential estimate, measured in the
coordinate of a reduced rational cusp, is essential.

\begin{theoremone}
Let $G$ be holomorphic on $\mathbb H$, with
$V=\Re G$ periodic of period one and bounded on $\Im z\ge1$.
Suppose that for every $\epsilon>0$
\[
 M(y):=\int_0^1|V(x+\ii y)|\,dx=O_\epsilon(y^{-\epsilon})
       \qquad (y\downarrow0).
\]
Suppose there is $\delta>0$ such that for each reduced fraction
$r=a/c$, $c>0$, there are real $A_r,B_r$ with
\[
 G(r+\ii t)=\ii A_r+B_r t+
              O_r\!\left(\exp[-\delta/(c^2t)]\right)
              \quad(t\downarrow0).
 \tag{1.1}
\]
Then $V=0$ and $G$ is a purely imaginary constant.
\end{theoremone}

There is no bound assumed on $A_r,B_r$, the implied constant, or how
small $t$ must be. The estimate concerns the complex function, including
its imaginary part.

\begin{proof}
We argue by contradiction in four steps.
\stephead{Step 1. Rescaling at points of nearly constant mean}
Suppose $V$ is nonzero. The Poisson formula from any horizontal line
holds above it, since $V$ is bounded there. Thus $M(y)$ decreases
weakly as $y$ increases, and is positive. For each integer $n\ge2$
choose $0<y_n\le1/n$ maximizing $y^{1/n}M(y)$ on that interval.
The maximum exists by the growth assumption with $\epsilon=1/(2n)$.
For every $s>0$ we have
\[
 \frac{M(sy_n)}{M(y_n)}\le\max(1,s^{-1/n}).
\]
Choose $x\in[0,1]$ with probability density
$|V(x+\ii y_n)|/M(y_n)$. Discard its zero set, of probability zero.
Write
\[
 v_{n,x}(z)=\frac{V(x+y_n z)}{V(x+\ii y_n)},\qquad v_{n,x}(\ii)=1 .
\]
By periodicity and the choice of density,
$\mathbb E|v_{n,x}(u+\ii s)|\le M(sy_n)/M(y_n)$.
The sign of the denominator is retained in $v_{n,x}$.

\stephead{A positive harmonic limit}
Put $P_s(u)=s/(\pi(s^2+u^2))$ and $v^-=\max(0,-v)$.
For $0<s<1$, Poisson integration of $v=v_{n,x}$ gives
\[
 0\le\mathbb E\int_{\mathbb R}P_{1-s}(u)v^-(u+\ii s)\,du
 \le\tfrac12\left(\frac{M(sy_n)}{M(y_n)}-1\right)\longrightarrow0 .
\]
This follows from $2v^-=|v|-v$ and $v(\ii)=1$. The sum of these
integrals for $s=2^{-j}$, $j\ge1$, with weights $4^{-j}$, consequently
tends to zero in expectation by dominated convergence.

Define $D(z)=1+|z|+(\Im z)^{-1}$. Since
$\mathbb E |v_{n,x}(z)|\le1+1/\Im z$,
\[
 \mathbb E\int_{\mathbb H}|v_{n,x}(z)|D(z)^{-6}\,d{\rm area}(z)
 \le C_0<\infty .
\]
Also $\mathbb E|v_{n,x}(2\ii)|\le1$. By Markov's inequality we can
choose $x_n$ for every sufficiently large $n$ so that for $v_n=v_{n,x_n}$ the weighted negative mass
tends to zero, the area integral is at most $10C_0$, and
$|v_n(2\ii)|\le 3/2$. Indeed the failure probabilities are $o(1)$,
at most $1/10$, and at most $2/3$, respectively. For the first bound
one can take the square root of the expectation as threshold.

The disk of radius $\Im z/2$ about $z$ has $D$ comparable to $D(z)$.
The submean inequality for $|v_n|$ gives
\[
                  |v_n(z)|\le C_1 D(z)^8 .                       \tag{1.2}
\]
By compactness for harmonic functions take a locally uniform limit $v$
along a subsequence. It is nonnegative. Indeed for each fixed $z$
choose $s=2^{-j}<\min(1,\Im z)$. The Poisson kernel from this line
to $z$ is bounded by a constant depending on $z,s$ times $P_{1-s}(u)$
on the entire line. The negative contribution tends to zero.
The strong minimum principle now gives
\[
                v>0,\qquad v(\ii)=1,\qquad |v(2\ii)|\le3/2.       \tag{1.3}
\]
The last inequality will exclude a limit proportional to $\Im z$.

\stephead{Step 2. Bringing a rational cusp into view}
Put $\tau_n=x_n+\ii y_n$. Choose a reduced $r_n=a_n/c_n$ such that
\[
 w_n(\tau)=-\frac1{c_n^2(\tau-r_n)},\qquad
 w_n(\tau_n)=X_n+\ii Y_n,\qquad Y_n\ge1/5.
\]
For instance use Dirichlet approximation with
$Q=\lceil y_n^{-1/2}\rceil$ to get $c_n\le Q$ and
$|c_n x_n-a_n|\le1/Q$. The formula for the imaginary part gives
the bound. Define $W=(w_n(x_n+y_n z)-X_n)/Y_n$ and denote its
inverse by $z=K_n(W)$. Both maps are real fractional linear
automorphisms fixing $\ii$. Thus $K_n$ lies in a compact group.
After a subsequence $K_n\to K$ in that group.

We use a polynomial distortion bound. Indeed
$(|W|^2+1)/\Im W$ is invariant under these rotations. In particular
\[
 |K_n W|\le (|W|+1)^2/ \Im W,\qquad
 1/\Im K_n W\le (|W|+1)^2/\Im W.
\]
For our estimates the bound $D(K_n W)\ll D(W)^3$
given by these formulas suffices.

Let $d_n=V(\tau_n)$ and $\beta_n=B_{r_n} y_n/d_n$.
The function
\[
 R_n(W)=\frac{G(\tau)-\ii A_{r_n}+\ii B_{r_n}(\tau-r_n)}{d_n},
 \qquad \tau=x_n+y_n K_n(W)
\]
has real part $v_n(K_n W)-\beta_n\Im K_n W$. On the vertical line
$\Re W=-X_n/Y_n$, the point $\tau$ is
$r_n+\ii/(c_n^2Y_n\Im W)$. Thus (1.1) gives
\[
 R_n(W)=O_n(e^{-\delta Y_n\Im W})\qquad(\Im W\to\infty)
\]
there. Both the line and the implied constant can vary with $n$.
On $\Im W\ge1/4$, the real part is bounded by
$C(1+|\beta_n|)(1+|W|)^m$ with a fixed $m$, by (1.2).
The gradient estimate for harmonic functions gives the same bound for
$|R_n'|$ on $\Im W\ge1/2$. Integrating from $\ii$ yields polynomial
growth for $R_n$ itself on this last half-plane, initially with a
constant depending on $n$.

\stephead{Step 3. Removing the unknown constants}
Fix $\sigma=\delta/5$. In the two quadrants cut out of $\Im W\ge1/2$
by the preceding vertical line, apply Phragm\'en--Lindel\"of to
\[
                 e^{-\ii\sigma W} R_n(W)/(W+\ii)^{m+2}.
\]
This is bounded on their edges for fixed $n$, and has growth of at
most exponential type, of order less than two. It follows that
$e^{\sigma\Im W}R_n(W)$ grows at most polynomially on $\Im W\ge1/2$.
Cauchy's estimate gives the analogous assertion for $R_n'$ on
$\Im W\ge1$. These bounds still depend on $n$.

Now $e^{-\ii\sigma(W-\ii)}R_n'(W)/(W+\ii)^m$ is bounded by
$C(1+|\beta_n|)$ on $\Im W=1$ by the real-part gradient estimate.
This bound holds throughout $\Im W\ge1$ because the function has
polynomial growth there. For clarity, divide by
$(1-\ii\epsilon(W-\ii))^k$ with $k$ larger than its growth degree,
apply the maximum principle on large half-disks, and let
$\epsilon\downarrow0$. The divisor has modulus at least one.
Integrating the resulting derivative estimate vertically from infinity,
where $R_n$ vanishes by the quadrant estimates, gives
\[
 |R_n(W)|\le C_2(1+|\beta_n|)(1+|W|)^m
                       e^{-\sigma(\Im W-1)},\qquad \Im W\ge1.    \tag{1.4}
\]
Here $C_2$ and $m$ are independent of $n$.

For $R\ge1$, $\Im K_n(\ii R)\ge R/(R^2+1)\ge1/(2R)$ by the
invariance of $(|W|^2+1)/\Im W$, because $K_n$ fixes $\ii$.
Evaluating the real part at $\ii R$ gives
\[
 \frac{|\beta_n|}{2R}\le C_R+C_2(1+|\beta_n|)(1+R)^m e^{-\sigma(R-1)}.
\]
Choose $R$ once so that the coefficient of $|\beta_n|$ on the right
is less than $1/(4R)$. Thus $\beta_n$ is bounded. Take a subsequence
with limit $\beta$. Passing to the limit in (1.4) gives, for every
fixed real $u$ and $Y\to\infty$,
\[
 v(K(u+\ii Y))=\beta\Im K(u+\ii Y)+O_u(e^{-\sigma Y/2}).         \tag{1.5}
\]
This passage explains why no uniform bound on the constants of
the original radial expansions is required.

\stephead{Step 4. The only possible positive limit}
Write $H(W)=v(K(W))$. This is strictly positive harmonic.
If $K$ fixes infinity, it is the identity since it fixes $\ii$.
Then $H(\ii Y)=\beta Y+O(e^{-\sigma Y/2})$.
The Herglotz representation of a positive harmonic function
\cite[Chapter I]{garnett} gives
\[
 H(u+\ii Y)=aY+
  \int_{\mathbb R}\frac{Y}{(s-u)^2+Y^2}\,d\mu(s),
 \qquad a\ge0,\quad\mu\ge0,\quad
 \int_{\mathbb R}\frac{d\mu(s)}{1+s^2}<\infty .
\]
This is the Poisson representation on the disk transported to the
half-plane, with the atom at infinity separated. Dividing by $Y$
and taking $Y\to\infty$ shows $a=\beta$ by dominated convergence.
The remaining integral on the imaginary axis is exponentially small.
Multiplying it by $Y$ and using monotone convergence gives
$\mu(\mathbb R)=0$. Thus $H(W)=\beta\Im W$.

If $K$ has a finite pole $u_0$, then
$\Im K(W)=d\Im W/|W-u_0|^2$ for some $d>0$.
Use (1.5) on the line through that pole. It gives
\[
                H(u_0+\ii Y)=\beta d/Y+O(e^{-\sigma Y/2}).
\]
The same representation forces $a=0$ and
$\mu(\mathbb R)=\lim_{Y\to\infty}YH(u_0+\ii Y)=\beta d$.
Consequently
\[
 \int_{\mathbb R}\frac{(s-u_0)^2}{(s-u_0)^2+Y^2}\,d\mu(s)
     =O(Y e^{-\sigma Y/2}).
\]
Multiply by $Y^2$ and use monotone convergence. The second moment
about $u_0$ vanishes, so $\mu=\beta d\,\delta_{u_0}$.
Once again $H(W)=\beta\Im K(W)$.

In either case $v(z)=\beta\Im z$. By (1.3) we must have $\beta=1$,
contradicting $|v(2\ii)|\le3/2$. This proves Theorem 1.
\end{proof}

\subsection*{A version for analytic identities}
Let $f,g$ be holomorphic on the disk with the same zero divisor and
$f(0)=g(0)\ne0$. Suppose the circular means of $\log^+|f|$ and
$\log^+|g|$ at radius $e^{-h}$ are $O_\epsilon(h^{-\epsilon})$ for
every $\epsilon>0$. At every primitive $c$th root $\xi$ suppose
\[
 \frac{f}{g}(\xi e^{-h})=\alpha_\xi e^{b_\xi h}
        +O_\xi(e^{-\delta/(c^2h)}),\quad
 |\alpha_\xi|=1,\quad b_\xi\in\mathbb R,\quad\delta>0
\]
with common $\delta$. Then $f=g$. Indeed apply Theorem 1 to
$\log(f/g)(e^{2\pi\ii\tau})$, choosing the disk logarithm zero at
the origin. Jensen's formula bounds the means of the absolute
logarithms by twice the positive means plus a constant. This gives
the required mean estimate. The radial logarithms have the prescribed
form by continuity. The application in Section 7 gives the details.

\section{The divisor of the quotient}
\begin{theoremtwo}
The functions $L_\lambda,E_\lambda$ have the same
zeros with multiplicities on the disk. In particular $U_\lambda$ is a
holomorphic unit with $U_\lambda(0)=1$.
\end{theoremtwo}

The proof occupies the rest of this section.

\subsection*{2.1. Product identities and modularity}
Write $q=e^{2\pi\ii\tau}$, $J_m=J(q^m)$, $\eta_m=q^{m/24}J_m$ and
$p_j=q^{1+{\bf1}_{j=2}}J_1^2J_{13}^2 P_j$.
Let $p=(p_0,p_1)^t$ and $\M=\left(\begin{smallmatrix}0&1\\-1&1\end{smallmatrix}\right)$.
We first show
\[
 p\slsh\gamma=\chi(a)p,\qquad
 \gamma=\begin{pmatrix}a&b\\13c&d\end{pmatrix}\in\Gamma_0(13),
 \quad \chi(2)=\M,
\]
where $\chi$ is the representation of $(\Z/13)^\times$ specified by its
generator $2$. Here $p\slsh\gamma=(13c\tau+d)^{-2}p(\gamma\tau)$.

For $j=0,1$ put $m_g=2-{\bf1}_{g\in S_j}$ for $1\le g\le6$.
Use the Klein forms of Eum, Koo and Shin \cite[(1.4) and Proposition 2.1]{eks}.
Multiplying the defining products gives
\[
 p_j=\eta_{13}^{24}\prod_{g=1}^6\mathfrak k_{(g/13,0)}(13\tau)^{m_g},
 \qquad
 \mathfrak k_{(g/13,0)}(13\tau)=
 q^{g(g-13)/26}\frac{(q^g,q^{13-g};Q)_\infty}{J_{13}^2}.
\]
Each index becomes $(ag/13,bg)$ under the matrix
$\left(\begin{smallmatrix}a&13b\\c&d\end{smallmatrix}\right)$ acting on $13\tau$.
Removing the integer shifts gives the multiplier
$(-1)^{\lfloor ag/13\rfloor+bg}e^{\pi\ii abg^2/13}$, and folding residues up to
sign costs nothing since $\mathfrak k_{(1-r,0)}=\mathfrak k_{(r,0)}$.
The weight is $12-\sum m_g=2$.

For $j=0,1$ the pairs $(\sum m_g g,\sum m_g g^2/13)$ are $(36,12),(37,13)$.
When $a=1+13t$ the total sign is therefore $+1$ in both cases. In the second
case the parity is $t+b(1+a)$, even since $b$ is odd when $a$ is even.
For $(a,b,c,d)=(2,-1,1,-6)$ the images are $p_1,-p_2=p_1-p_0$.
Here we used $P_0-P_1=qP_2$ as in the introduction.
This proves the transformation law by the homomorphism $\gamma\mapsto a\bmod 13$.
At the cusp zero, put $\tau=-1/(x+\ii Y)$ with $x$ bounded. The eta
transformation gives $|J_m(q)|\asymp J_m(|q|)\asymp
Y^{1/2}e^{-\pi Y/(12m)}$. Since $|P_j(q)|\le1/J_1(|q|)$, the vector
decays exponentially. It is holomorphic at both cusps.

For $D(x,y)=x_0y_1-x_1y_0$, $C(x,y)=x_0y_0-x_1y_0+x_1y_1$
we use the pair $(p(\tau),p(2\tau))$.
On $\Gamma_0(26)$ the vectors $p(\tau),p(2\tau)$ have identical action,
since the matrix on $2\tau$ has upper-left entry $a$ as well. Both pullbacks
are holomorphic at every cusp. Directly $D,C$ are invariant under simultaneous
$\M$, so they give holomorphic weight-four forms with trivial character.
The targets are respectively
$\eta_1^3\eta_2\eta_{13}\eta_{26}^3$ and
$\eta_1\eta_2^3\eta_{13}^3\eta_{26}$.
They have the same weight and character by the eta-quotient criterion
(the two weighted sums are both $96$ or both $72$, respectively, and the
level products are squares). All exponents are positive.

For $\Gamma_0(26)$ the index is $42$ and the valence bound is $14$. After removing the common
$q^3J_1^2J_2^2J_{13}^2J_{26}^2$, multiplying the finite factors up to degree
$11$ gives the same coefficients on both sides in each row,
\[
\begin{array}{c|rrrrrrrrrrrr}
n&0&1&2&3&4&5&6&7&8&9&10&11\\\hline
D&0&1&-1&0&-1&1&-1&1&-1&2&-2&2\\
C&1&1&1&2&2&3&4&5&6&8&10&12
\end{array}
\]
Both differences vanish to order at least $15$.

\subsection*{2.2. The elliptic zeros and the shift equations}
Define
\[
 A(q)=\prod_{k\ge1}(1+q^k),\quad B(q)=A(Q),\quad R(q)=A(q)/B(q).
\]
Dividing the weight-four identities on the preceding page by their
common factor yields
$D(P(q),P(q^2))=q/R(q)$, $C(P(q),P(q^2))=R(q)$,
where $P=(P_0,P_1)^t$. Equivalently
\[
 E_\lambda(q) E_{\ul}(q^2)=R(q)-\ul q/R(q).
 \tag{1}
\]

\begin{lemma}
Each $E_\lambda$ has only simple zeros forming one elliptic orbit of order three.
The functions $E_{\ul}(v)$ and $E_{\ul}(v^4)$ have no common zeros on
$0<|v|<1$.
\end{lemma}

\begin{proof}
The scalar form $p_0-\lambda p_1$ has weight two with
finite-order character, because $(1,-\lambda)\M=\lambda(1,-\lambda)$.
This character is trivial on the two primitive parabolic stabilizers.
Both cusp orders are positive integers by the preceding calculation. The total weighted
order is $2\cdot14/12=7/3$ by valence, applied if desired to the sixth
power. Thus the cusp orders are one each and the remaining $1/3$ is
one simple zero at an elliptic point of order three. The prefactor
$qJ(q)^2J(Q)^2$ has no zeros in the punctured disk.

If both $v=e^{2\pi\ii z}$ and $v^4$ are zeros, then the lattices
$\Z+\Z z$ and $\Z+4\Z z$ are each stable under a primitive cube root of
unity, hence under the same root $\alpha$. Indeed an elliptic stabilizer
acts by multiplication by a unit of order three or six on the lattice.
The cyclic quotient of order four inherits the action of $\alpha$.
Reducing the quotient modulo two would give a one-dimensional
$\mathbb F_2$-space with an endomorphism satisfying $X^2+X+1=0$,
a contradiction.
\end{proof}

\subsection*{The shift system}
Choose $q^{1/8}$ locally, using compatible powers throughout. Let
$F(m,n)=q^{mn/2}M_{n,13m}$ for all integers $m,n$.
Cancelling the last factor of each factorial gives
\begin{align*}
 F(m,n)&=q^{-m/2}F(m,n+1)+q^{(n-4m)/2}F(m+1,n+4),\\
 F(m,n)&=q^{-n/2}F(m+1,n)+q^{(13m-4n)/2}F(m+4,n+13).
\end{align*}
The series converge normally on compact subsets of any branch
neighborhood away from zero, by the quadratic decay.

\subsection*{2.3. A normalized eigenarray}
Define the operator on arrays
\[
 (\rho F)(m,n)=(-1)^nq^{m-1}F(a,b),
 \qquad (a,b)=(2-4m+n,7-13m+3n).
\]
The affine map has order three and the three orbit points sum to $(3,9)$,
so $\rho^3=-1$. Substitution in the two shift equations gives the first
at $(a,b-1)$ and the second at $(a-4,b-13)$, each solved for $F(a,b)$.
Thus $\rho$ preserves the shift system. In particular
\[
 (\rho^2F)(0,n)=-q^n F(1-n,2-4n),\qquad
 Z=(1-\rho^2-\lambda(1+\rho))F,\qquad \rho Z=\lambda Z .
\]
At the origin $(\rho F)(0,0)=q^6 M_{7,26}$ and
$(\rho^2F)(0,0)=-qM_{2,13}$, so $Z(0,0)=L_\lambda$.

For any solution $W$ of the shift equations write $V_n=W(0,n)$, let $E$
shift $n$ forward, and put $c(X)=\prod_{j=0}^3(X-q^j)$. Iteration gives
\[
 W(m,n)=q^{2m^2-mn/2}\prod_{j=0}^{m-1}(1-q^{-j}E)V_{n-4m},\qquad m\ge0.
\]
The second shift equation at $(0,n+4)$ now yields
\[
 q^{4n+16}V_{n+4}-q^{3n+14}(V_n-V_{n+1})-c(E)V_{n+1}=0.
 \tag{2}
\]
Five consecutive values determine the row, since the two outer
coefficients are nonzero. The displayed iteration and the second shift
equation determine the remaining rows in both directions.

If $\rho W=\lambda W$, applying this at $(0,-2),(0,-1),(0,0)$ gives
\begin{align*}
 V_1&=\lambda q V_{-2}=V_0+\lambda q V_{-1},\\
 \lambda V_0&=V_{-1}-(1+q^{-1})V_0+q^{-1}V_1 .
\end{align*}
In particular $V_{-1}=V_0$. Finally
$\lambda^2 V_{-3}=-q^{-3}W(4,14)=-q^{-5}c(E)V_{-2}$
and (2) give $(\lambda^2-1)V_{-3}=-q^{-1}V_1-V_{-2}$.
Therefore the five values $V_{-3},\ldots,V_1$ are holomorphic multiples
of $V_0$ off zero. Applying these formulas to $Z$ gives
$Z=L_\lambda N$ for a holomorphic eigenarray with $N(0,0)=1$,
even at zeros of $L_\lambda$. Indeed define $N$ by these recurrences
from $V_0=1$. All required identities hold wherever $L_\lambda\ne0$
and extend by analytic continuation.

\subsection*{2.4. The four boundary values detect the eigenarray}
For every solution of (2) put $w_n=q^{n^2/8}V_n$ and consider the
boundary map
\[
 \mathcal B(V)_j=\lim_{n\to-\infty,\ n\equiv j\ (4)} w_n,
 \qquad j\bmod 4 .
\]
\begin{lemma}
The boundary map exists, is locally holomorphic in the
initial data and $q$, and has rank four for each fixed $0<|q|<1$.
\end{lemma}

\begin{proof}
Solving (2) for $w_n$ gives
\[
 w_n=w_{n+4}+q^{-n/4-1/8}w_{n+1}
 -\sum_{j=0}^4 [X^j]c(X)\,
 q^{-3n-14-n(j+1)/4-(j+1)^2/8} w_{n+1+j}.
\]
On a compact branch neighborhood with $|q|\le r<1$, each correction
coefficient is $O(r^{-n/4})$ as $n\to-\infty$.
For $Y_n=(w_n,\ldots,w_{n+4})^t$ the four-step map
$Y_n\mapsto Y_{n-4}$ thus equals $P+O(r^{-n/4})$, with
$P(a,b,c,d,e)^t=(a,b,c,d,a)^t$.
In the maximum norm $\|P\|=1$ and $P^2=P$. The product of these maps
is bounded by a convergent product of $1+O(r^{-n/4})$. Its first four
coordinates have summable successive differences, and the fifth limits
to the first. This proves local uniform convergence. Starting at $n$
sufficiently negative, divisible by four, the first four limiting
coordinates differ from the initial four by at most
$O(r^{-n/4})\|Y_n\|$. On the subspace with last coordinate zero this
map is invertible. Thus the rank is four.
\end{proof}

\subsection*{Boundary values of the three shifts}
Use $\theta_j(v)=\sum_{l\equiv j\ (4)} v^{l^2/8}$, with $Q^{1/8}=q^{13/8}$.
Writing $\mathcal B(W)$ for the boundary of row zero of an array gives
\[
 \mathcal B(F)_j=\theta_j(q)/J(q),\qquad
 \mathcal B(\rho F)_j=(-1)^j q^{-1/2}\theta_{j+2}(Q)/J(Q),\qquad
 \mathcal B(\rho^2F)_j=0.
\]
Indeed the first two completed exponents after normalization are
\[
 2(r+n/4+13s/4)^2+39s^2/8-13ns/4,\qquad
 26(s+(n+2+r)/4)^2+3r^2/8+(1/2-n/4)r-1/2 .
\]
In the first only $s=0$ survives, and in the second only $r=0$,
by bounded translated Gaussian sums and bounded reciprocal factorials.
The last limit follows from the formula for $\rho^2F$ in Section 2.3.
Since $\theta_1(q)$ is nonzero by the triple product, the kernel on
solutions of (2) is spanned by the row of $\rho^2 F$. It cannot contain
the row of $N$. Such proportionality would hold for the entire arrays by
the shift equations, whereas $\rho^2F$ is not an eigenarray since its
rotation $-F$ has nonzero boundary.

\subsection*{2.5. Identifying the common zero divisor}
Put $u=q^{1/2}$ and
\[
 D_j=\theta_j(q)/J(q)+\ul(-1)^j u^{-1}\theta_{j+2}(Q)/J(Q).
\]
By the preceding pages,
\[
 L_\lambda\mathcal B(N)_j=\mathcal B(Z)_j=\ul D_j .
\]
The vector $\mathcal B(N)$ is holomorphic locally and nowhere zero.
Thus the vanishing order of $L_\lambda$ at any point equals the minimum
of the vanishing orders of the four $D_j$.

\subsection*{Theta factorization}
The triple product gives
\[
 \frac{\theta_1(q)}{J(q)}=\frac{\theta_3(q)}{J(q)}
    =q^{1/8}A(q)^2,\qquad
 \frac{\theta_0(q)\mp\theta_2(q)}{J(q)}=A(\pm u)^{-2}.
\]
For example the odd sum after removing $q^{1/8}$ is
$\sum_{j\ge0}q^{j(j+1)/2}=J(q^2)^2/J(q)$.
The even difference is $\sum_{j\in\Z}(-1)^j u^{j^2}$ before dividing by
$J(q)$. Hence (1) gives
\begin{align*}
 D_1=D_3&=q^{1/8} A(q)B(q) E_\lambda(q)E_{\ul}(q^2),\\
 D_0-D_2&=\frac{-\ul}{uA(u)B(u)} E_\lambda(q)E_{\ul}(u),\\
 D_0+D_2&=\frac{\ul}{uA(-u)B(-u)} E_\lambda(q)E_{\ul}(-u).
\end{align*}
All prefactors are units off zero. The remaining factors
$E_{\ul}(q^2)$ and $E_{\ul}(u)$ cannot vanish together by the lattice
lemma, since $q^2=u^4$. The minimum of the four orders is therefore
exactly the order of $E_\lambda(q)$.

This proves equality of the divisors, including multiplicities.
At zero the two functions have identical constant term
$1-\lambda=\ul$, a unit in $\Z[\lambda]$. Formal division gives $U_\lambda\in1+q\Z[\lambda][[q]]$ as well.
This completes the proof of Theorem~2.

\section{Gluing the saddle expansions}
In this section $P_i(x)$ denotes an auxiliary finite product,
distinct from the conjectural product $P_j(q)$. The exponent
$P(r,s)$ is the quadratic part of the summand.
Introduce two independent variables $\mathbf t=(t_1,t_2)$, multiplying
every summand of $M_{n,13m}$ by $t_1^rt_2^s$. Denote either deformed
$H_j$ ($j=0,1$) by $H(\mathbf t,q)$. Put
\[
 K=\begin{pmatrix}4&13\\13&52\end{pmatrix},\quad
 d=(1,13),\quad \xi_1=\xi,\quad \xi_2=\nu=\xi^{13},
 \quad (L_1,L_2)=(L,N)
\]
where $L_i$ is the order of $\xi_i$. Near $\mathbf t=0$ solve
\[
 z=t_1\alpha^4\beta,\quad w=t_2\alpha^{13}\beta^4,\qquad
 u=\alpha^L=1-z^L,\quad y=\beta^N=1-w^N
\]
with $\alpha(0)=\beta(0)=1$. Set
\[
 \begin{split}
 D&=(4-3u)(4-3y)-13(1-u)(1-y),\\
 S(z,w)&=-\Li_2(z^L)/L^2-\Li_2(w^N)/(13N^2),\\
 l&=(\log\alpha,(\log\beta)/13)^t,\qquad
 V_L=S(z,w)-l^t K l/2 .
 \end{split}
\]
At $\mathbf t=\mathbf1$ take the positive solution. If
$a=1-\zeta-\zeta^{-1}-\zeta^5-\zeta^{-5}$, $\zeta=e^{2\pi\ii/13}$,
$b=(1-a)/a^4$, then $(u,y)=(a,b)$ for $L=N$, and $(b,a)$ for
$L=13N$. These relations follow from the cubic for $a$ below.
The numbers $u,y$ are units and $D$ is $13$ times a unit.

\begin{gluinglemma}
Write
$H(\mathbf t,\xi e^h)=e^{V_L/h}A_\xi(\mathbf t,h)$ formally at
$\mathbf t=0$, using the saddle expansion on the next page. Its positive
specialization is also the asymptotic expansion at $\mathbf t=\mathbf1$
as $h\uparrow0$. For any odd $\gamma>0$ coprime to $L$ define
\[
 B_{\xi,\gamma}(\mathbf t,h)=
 A_{\xi^\gamma}(\mathbf t,\gamma h)^\gamma
 A_{\xi^{-1}}(\mathbf t,-h).
\]
If $p\equiv-1\bmod 13L$ is a prime not dividing $2\gamma$, put
$\eta=\xi\zeta_p$ with $\zeta_p$ primitive of order $p$.
Then $B_{\xi,\gamma}(\mathbf1,\log(1+X))$ is integral at every prime over
$p$, and substituting $X=\zeta_p(1+X')-1$ gives exactly
$B_{\eta,\gamma}(\mathbf1,\log(1+X'))$ as a power series in $X'$.
\end{gluinglemma}

The balanced product is inspired by Garoufalidis, Scholze, Wheeler and
Zagier \cite[\S3.3, (212)]{gswz}. We give the argument for these unequal bases,
including the specialization at the chosen cubic root.

\begin{proof}
We first describe the formal expansion and identify it with the asymptotic one.
\stephead{Formal expansion and its positive specialization}
Write $P(r,s)=2r^2+13rs+26s^2$ and define $c_{ab}$ by
\[
 \xi^{P(r,s)}=\sum_{a\bmod L,\,b\bmod N} c_{ab}\xi^{ar}\nu^{bs}.
\]
Write $\partial$ for logarithmic derivatives in the two arguments.
Apply $\exp(h\partial^tK\partial/2)$ to
\[
 \sum_{a,b}c_{ab}\prod_{i=1}^2
 \frac{1}{(\xi_i^{a_i+n_i}t_i e^{d_i n_i h}\,;\,
                 \xi_i e^{d_i h})_\infty},\qquad
 (a_1,a_2)=(a,b),\quad(n_1,n_2)=(n,m).
\]
Here $(x;q)_\infty=\prod_{k\ge0}(1-xq^k)$. Euler's identity shows
coefficientwise in $\mathbf t$ that the result is the deformed
$M_{n,13m}$. Before the translations by $d_i n_i h$, the logarithm of
the product has singular part $S(\mathbf t)/h$ and constant term
$\sum_i\log P_i(\xi_i^{a_i+n_i}t_i)$, with
\[
 P_i(x)=\prod_{k=0}^{L_i-1}(1-\xi_i^k x)^{k/L_i-1/2}.
\]
Take logarithms with value zero at $x=0$ for $|x|<1$. To see the formula, group the factors by residue $k$ and expand
$e^{kd_i h j}/(1-e^{L_i d_i h j})$ in the logarithmic series with
index $j\ge1$. Terms of degree $r\ge1$ involve
$\Li_{1-r}(\xi_i^{k+a_i+n_i}t_i)$, rational with denominator a power
of $1-t_i^{L_i}$ after clearing factors.

The heat operator is formal Gaussian averaging under
$\mathbf t\mapsto\mathbf t e^\lambda$ with covariance $hK$.
Translate $\lambda$ by $Kl$, giving arguments $(z,w)$.
The Gaussian contributes $\exp(-l^tKl/(2h)-l^t\lambda/h)$
in the new coordinates. Since $\partial S(z,w)=l$, the linear terms
cancel, leaving $e^{V_L/h}$ and the quadratic part. Absorb the latter
into a covariance $hJ^{-1}$ with multiplier $(D/(uy))^{-1/2}$, where
\[
 J=K^{-1}-\partial^2 S(z,w)
   =K^{-1}+\operatorname{diag}\big((1-u)/u,(1-y)/(13y)\big),
 \qquad \det(KJ)=D/(uy).
\]
The Gaussian identities follow by completing the square with an
arbitrary linear source and comparing monomials. They apply
coefficientwise because $l$ and $\partial^2 S$ vanish at $\mathbf t=0$.
Giving $\lambda$ weight one and $h$ weight two, the unabsorbed terms
from $S/h$ have positive weight apart from $n\log\alpha+m\log\beta$.
Odd Gaussian moments vanish. Thus every coefficient requires only
finitely many further moments.

\stephead{Rationality and changes of branch}
For $\mathbf t=\mathbf1$ and $h=-\epsilon<0$ the same calculation
follows by integrating at $\lambda=Kl+\ii\theta$, $\theta\in\mathbb R^2$,
with density
\[
 \frac{\exp(\lambda^tK^{-1}\lambda/(2\epsilon))}
 {2\pi\epsilon\sqrt{\det K}}\,d\theta .
\]
Indeed both shifted arguments have modulus $<1$ for the nonnegative
shifts used here. Expanding absolutely and integrating each exponential
gives the required coefficients by the Gaussian Fourier transform.
The product expansions above hold to each fixed order uniformly there.
For example the Taylor remainder of
$e^{-kx}/(1-e^{-L_i x})$ after removal of its pole is bounded by
$C_r x^{r+1}$ on $x>0$ after degree $r$. Geometric decay in $j$
sums this bound. On the contour the real part of the dilogarithm sum
in the exponent is maximal at the center by positivity of its
coefficients. The Gaussian gives strict quadratic decay.
Taylor expansion after scaling the imaginary variables by $\sqrt{-h}$
therefore gives the same moments. One can restrict the scaled variables
to a ball of radius $|h|^{-1/10}$ and integrate the Taylor remainders
against a Gaussian majorant. This identifies the formal series with the
actual asymptotics without an undetermined scalar.

Put $x_1=z,x_2=w$, $\alpha_1=\alpha,\alpha_2=\beta$, and
\[
 d_{i,j}=(x_i;\xi_i)_j\,\alpha_i^{-j},\qquad
 (x;\xi)_j=\prod_{k=0}^{j-1}(1-\xi^k x)\quad(j\ge0).
\]
These are periodic modulo $L_i$ and
$P_i(\xi_i^j x_i)=P_i(x_i)d_{i,j}$ on the original branch.
For the deformed $M_{n,13m}$ the amplitude after removing $e^{V_L/h}$
is
\[
 \frac{P_1(z)P_2(w)}{\sqrt{D/(uy)}}\,
 \alpha^n\beta^m
 \sum_{a,b} c_{ab}\,d_{1,a+n}d_{2,b+m}\,R_{a+n,b+m}(h).
\]
Here $R(0)=1$ and, for fixed $n,m$, every coefficient belongs to
\[
 R_L=\Q(\xi)[z,w,\alpha^{\pm1},\beta^{\pm1},D^{-1}],
 \qquad \alpha^L=1-z^L,\quad\beta^N=1-w^N .
\]
In fact the logarithmic derivatives of $P_i$, the higher Euler terms,
and derivatives of $S$ of order at least two are rational with these
denominators. The matrix $J^{-1}$ adds only $D$. The two frequency
indices in $R$ occur solely through $\xi^{a+n}z$ and $\nu^{b+m}w$,
with all other variable dependence through $u,y$.
The external powers of $q$ in $H_j$ give the same formula by linearity.

\stephead{Descent of the balanced product}
Replace $(\alpha,\beta)$ by $(\xi^r\alpha,\nu^s\beta)$ keeping
$\mathbf t$ fixed. Then $(z,w)$ acquires multipliers $(\xi^A,\nu^B)$
where $A=4r+13s$ and $B=r+4s$. For $i=1$ the new $d_{1,j}$ is
$\xi^{-rj}d_{1,j+A}/d_{1,A}$ and likewise for $i=2$.
The $R$ indices translate by $(A,B)$. The prefactor
$\alpha^n\beta^m$ cancels the shift part of the phases. Since
\[
 c_{a-A,b-B}\xi^{-r(a-A)}\nu^{-s(b-B)}
   =\xi^{P(r,s)}c_{ab}
\]
by Fourier inversion and the quadratic identity for $P$, the rational
part of the amplitude (after removing the two $P_i$ and the determinant)
is multiplied by $\xi^{P(r,s)}/(d_{1,A}d_{2,B})$.

For the product $B_{\xi,\gamma}$ the determinant power is integral.
So are the exponents in the product
$P_{i,\xi_i^\gamma}(x_i)^\gamma\,P_{i,\xi_i^{-1}}(x_i)$, in which the
second subscript specifies the root in the definition of $P_i$.
Indeed at $1-\xi_i^j x_i$ the exponent equals
\[
 \frac{\gamma[\gamma^{-1}j]_{L_i}+[-j]_{L_i}}{L_i}
        -\frac{\gamma+1}{2},
\]
using least nonnegative residues. Thus the product is in $R_L[[h]]$.
Under the branch change the two $P_i$ products cancel precisely the
$d$ denominators above. To see this, choose $r',s'$ satisfying
$\gamma r'\equiv r\bmod L$, $\gamma s'\equiv s\bmod N$, and
use $-r,-s$ for the inverse root. Apply the formula for
$P_i(\xi_i^j x_i)/P_i(x_i)$ on the initial branch to each factor.
The resulting product is an equality of rational functions by
expansion at the origin. The residual multiplier is
$\xi^{\gamma^2P(r',s')-P(r,s)}=1$.
Here $13N$ is a multiple of $L$, as required for the congruence.

Consequently each coefficient is a polynomial in $\alpha^{\pm L}$,
$\beta^{\pm N}$ and $D^{-1}$ over $\Q(\xi)[t_1,t_2]$.
Indeed replace $z,w$ by their expressions in $\mathbf t,\alpha,\beta$
then average over all these branch changes. This argument applies at
any order $L$, including orders divisible by $13^2$.

\stephead{Integral expansions and specialization}
Let $\mathcal O$ be the integers of a finite extension of $\Q_p$
containing the roots and algebraic numbers in the specialization.
Work in the $\mathcal O$-model $R$ of $R_L$ given by the same generators
and relations. The expansion $R\to\mathcal O[[\mathbf t]]$ is injective
even after reduction modulo the uniformizer. In fact the product of
the two Fermat curves is geometrically integral since $p\nmid L$.
For each curve this follows from Eisenstein at $x_i=1$ over an
algebraic closure of the residue field. The expansion is the local
expansion at a smooth point with parameters $t_1,t_2$, since the
Jacobian there is invertible and $D=1$. The same reasoning works in
characteristic zero. Thus an element of $R[1/p]$ whose expansion is
integral belongs to $R$, by clearing a minimal power of the uniformizer.
Also the $p$-adic completion $\widehat R$ injects into
$\mathcal O[[\mathbf t]]$, by successive reduction.

When using $q^{-1}$ all identities before specialization are formal
in $\mathbf t$, with rational functions of $q$ as coefficients.
The coefficient of each $\mathbf t$-monomial of
\[
 H(\mathbf t,q^\gamma)^\gamma H(\mathbf t,q^{-1})
\]
is a rational function of $q$ with integral Laurent numerator and
cyclotomic denominators. At any root of order coprime to $\gamma$ its
formal expansion has no pole. Indeed the factors $e^{V_L/h}$ cancel,
since all orders of the two bases agree between the two terms.
After cyclotomic cancellation all remaining denominator factors have
order sharing a prime with $\gamma$. They are units at $\xi$ over
$p$, since any root reducing to $\xi$ has order $Lp^j$.
Thus the Taylor coefficients in $X$ are integral, and reexpanding at
$X=\zeta_p(1+X')-1$ agrees coefficientwise in $\mathbf t$ with the
rational expansions at $\eta$. By the previous paragraph the
coefficients at $\xi$ belong to $R$, so the reexpansion has coefficients
in $\widehat R$.

It remains to justify evaluating this equality at $\mathbf t=\mathbf1$.
In $\widehat R$ solve the two equations for $\alpha,\beta$ with
$\mathbf t$ replaced by $\mathbf t^p$, starting at $\alpha^p,\beta^p$
modulo the uniformizer. The logarithmic Jacobian of
$(\alpha^L+z^L-1,\beta^N+w^N-1)$ with respect to $\alpha,\beta$
has determinant $LN D$. At the starting point this is a unit modulo
the uniformizer by Frobenius. Hence a unique lift
$\widetilde\alpha,\widetilde\beta$ exists by successive linear correction.

\stephead{Matching the two orders}
For the saddle series of order $Lp$, let $\alpha',\beta'$ be the
branches at the origin. The equations give
\[
 (\alpha')^p=\widetilde\alpha,\qquad
 (\beta')^p=\widetilde\beta
\]
as series in $\mathbf t$. Indeed both sides solve the same equations
of order $L$ at $\mathbf t^p$ with constant terms one.
In particular the order-$Lp$ series coefficients, by branch descent,
belong to $\widehat R[1/p]$ upon replacing
$(\alpha')^{Lp},(\beta')^{Np}$ by
$\widetilde\alpha^L,\widetilde\beta^N$. The new $D$ is invertible there
since it reduces to $D^p$. The injection into
$\mathcal O[[\mathbf t]][1/p]$ now identifies them with the reexpanded
coefficients from order $L$. This step avoids reducing a Fermat curve
of degree divisible by $p$.

Evaluate $R$ at the positive saddle with $\mathbf t=\mathbf1$.
All inverted elements are units at $p$, so the evaluation extends to
$\widehat R$. The two numbers
$\widetilde\alpha^L,\widetilde\beta^N$ there reduce to
$u^p,y^p$, which equal $u,y$ in the residue field since
$p\equiv-1\bmod 13$ and $u,y$ are in the real cyclotomic field of
conductor $13$. They solve
\[
 U+U^4Y^{L/N}=1,\qquad Y+U^{13N/L}Y^4=1 .
\]
The determinant of the logarithmic Jacobian here is $D$, a unit. Thus these numbers
are precisely $u,y$ by uniqueness of the lift. They are also the
positive saddle powers at order $Lp$, since $L/N$ is unchanged.
By descent this identifies every coefficient after evaluation.
The evaluation commutes with reexpansion by $p$-adic continuity.
This proves the gluing lemma.
\end{proof}

\subsection*{Which parts use the progression?}
The integrality at $\xi$ itself holds for every prime $p\nmid13L\gamma$.
Only the last step, identifying the positive branch without a change of
embedding, uses the congruence on $p$. Also, any fixed algebraic
integer linear combinations of $H_0,H_1$ may be used independently in
the two factors. Their coefficients stay fixed in the deformation,
and the common singular factor cancels before specialization.
The proof extends the coefficient ring by these constants.

\subsection*{The cubic and the action}
For the positive branch above, direct use of the thirteenth cyclotomic
polynomial gives
\[
 a^3-4a^2+a+1=0,\qquad b=15a^2-66a+41,\qquad
 1-a=a^4 b,\quad 1-b=b^4a^{13}.
\]
In particular $0<a,b<1$. The cubic norms of $a,b,-2+4a-a^2$ are
$-1,-1,1$. Reduction in this cubic gives $D=13(-2+4a-a^2)^2$.
Let $\mathcal L(x)=\Li_2(x)+\tfrac12\log x\log(1-x)$.
At $\mathbf t=\mathbf1$, $Kl=(\log z,\log w)^t$ and hence
\[
 -V_L=\frac{\mathcal L(1-u)}{L^2}
       +\frac{\mathcal L(1-y)}{13N^2}
     =\frac{C}{LN}.
\]
Indeed $13\mathcal L(a)+\mathcal L(b)=5\pi^2/3$ by
\cite[Theorem 2.2]{hb} and
$\mathcal L(x)+\mathcal L(1-x)=\pi^2/6$.
This is the sole dilogarithm evaluation needed below.

\providecommand{\tr}{\operatorname{tr}}
\providecommand{\cX}{\mathsf X}
\providecommand{\cY}{\mathsf Y}
\providecommand{\cU}{\mathsf U}
\providecommand{\cV}{\mathsf V}
\section{A cyclic norm identity}
Let $\xi$ be a root of unity of order $L$ prime to $6$. Write
$\nu=\xi^{13}$, $N=\operatorname{ord}(\nu)$, $a_0=L/N$ and $b_0=13/a_0$.
This includes $L=13^k$ and $13^k p$ for $k\ge0$ and any prime
$p\equiv-1\pmod{78}$. Consider the five pairs
\[
 1-u=u^4y^{a_0},\qquad 1-y=y^4u^{b_0},\qquad
 D=(4-3u)(4-3y)-13(1-u)(1-y).
\]
Indeed set $(z,v)=(y,u)$ if $L=13N$, and $(z,v)=(u,y)$ if $L=N$.
Then $v=(1-z)/z^4$ and
\[
 1-v-v^4z^{13}=-P(z)/z^4,\qquad
 P(z)=(z^2-z+1)(z^3-4z^2+z+1),\qquad D=-zvP'(z).
\]
The last identity follows by differentiation at a root.
All roots are simple. The two nonreal pairs have $u=y$ a primitive
sixth root of unity.

On arrays with $w_{m+N,n}=y w_{m,n}$, $w_{m,n+L}=u w_{m,n}$ use
the forward shifts $T_m,T_n$ and put
\[
 \cX=T_n,\quad \cY=\xi^{n+2}T_mT_n^4,\qquad
 \cU=T_m,\quad \cV=\nu^{m+2}T_m^4T_n^{13},\qquad
 A=\cX+\cY,\quad B=\cU+\cV.
\]
Define
\[
 h_\xi(w)=\binom{w_{0,0}+\xi w_{1,2}}{w_{0,0}+\xi^6w_{2,7}}
           =\binom{h_0}{h_1}.
\]
These are the two shift combinations for $H_0,H_1$.

\begin{proposition}
The simultaneous equations $Aw=Bw=w$ cut
out a line. At each real pair, every generator $w$ and either root
$\lambda$ of $\lambda^2-\lambda+1=0$ satisfy
\[
 \frac{LN}{D d_w}\,|h_0-\lambda h_1|^2=1,\qquad
 d_w=\sum_{m\bmod N,\ n\bmod L} w_{m,n}\overline{w_{-m,-n}} .
\]
\end{proposition}

\begin{proof}
We first show that the fixed space is a line.
\stephead{The projector}
The two pairs of operators commute with each other, while
$\cX\cY=\xi\cY\cX$, $\cU\cV=\nu\cV\cU$.
The Gaussian binomial theorem gives
\[
 A^L=\cX^L+\cY^L=u+u^4y^{a_0}=1,\qquad
 B^N=\cU^N+\cV^N=y+y^4u^{b_0}=1 .
\]
Put $\Pi=\sum_{0\le d<L,\,0\le a<N} A^d B^a$. Then $\Pi/(LN)$ is
the projector onto the common fixed space. Conjugating by the four
generators shows that $\cX^i\cY^j\cU^k\cV^l$ has zero trace unless
$L\mid i,j$ and $N\mid k,l$. Consequently $\tr\Pi=LN$, proving the
line assertion.

\stephead{A trace over the five pairs}
For any pair take $w$ as above and $\widetilde w$ a generator with
$\xi$ inverted and $u,y$ unchanged. Use
$d_w=\sum_i w_i\widetilde w_{-i}$, with $i$ running over a period.
At real pairs take $\widetilde w=\bar w$.
Transposing the four shifts gives the left fixed vector
$\ell_i=\widetilde w_{-i}$, with inverse quasiperiods.
Thus $d_w\ne0$ and, extending the matrix columns by inverse quasiperiods,
\[
 \Pi_{i,-j}=LN\,w_i\widetilde w_j/d_w,\qquad
 C=LN\,h_\xi(w)h_{\xi^{-1}}(\widetilde w)^t/d_w .
\]
In particular $C$ is a contraction of these entries of $\Pi$. We claim
\[
 \sum_{P(z)=0}\frac{C}{D}=\begin{pmatrix}2&1\\1&2\end{pmatrix}.
\]

Write $O=(0,0)$, $I=(1,2)$, $J=(2,7)$, and $(m,n)=i+j$ for
$i,j\in\{O,I,J\}$. A word of $A^d B^a$ with $b$ letters $\cY$
and $c$ letters $\cV$ contributes to $\Pi_{i,-j}$ precisely when
\[
 \alpha=(d+3b+13c+n)/L,\qquad \beta=(a+3c+b+m)/N
\]
are integers. Its value is then $u^\alpha y^\beta$ times a phase independent
of $u,y$. Put $(s,r)=(\alpha,\beta)$ for $L=13N$, and
$(s,r)=(\beta,\alpha)$ for $L=N$, so the monomial is $v^s z^r$.
If $s=0$ only the identity at $i=j=O$ occurs. Otherwise
\[
\begin{array}{c|ll}
 & L(4s-r)\le4L & L(r-3s)\le2L\\ \hline
 L=13N &4d-b+13(c-a)+4n-13m &13a+4b-3d+13m-3n\\
 L=N   &4a-c+b-d+4m-n & d+4c-3a+n-3m
\end{array}
\]
by $0\le b\le d<L$, $0\le c\le a<N$.
In the first row equality on the left requires $i=j=J$, $d=L-1$,
$b=0$, $c=a$, hence $a=N-1$ by integrality. Equality on the right
requires $i=j=I$, $a=N-1$, $b=d=L-1$, hence $c=0$.
In the second row equality on the left requires $i=j=I$, $a=N-1$,
$c=0$, $b=d$, hence $d=L-1$. Equality on the right requires $i=j=J$,
$d=L-1$, $c=a=N-1$, hence $b=0$. In both rows the values $(s,r)$
are $(2,4)$ on the left and $(4,14)$ on the right. The unique words
for $I,I$ and $J,J$ have phases $\xi^{2b^2+2b}=1$ and
$\nu^{2c^2+2c}=1$, respectively. The outside phases cancel.

To sum over the pairs, write $h_\xi(w)=\sum_i c_iw_i$ with
$c_O=(1,1)^t$, $c_I=(\xi,0)^t$, $c_J=(0,\xi^6)^t$, let $\widetilde c$ be
$c$ with $\xi$ inverted, and consider
\[
 g(z)=\sum_{i,j}c_i\,\widetilde c_j^{\,t}\,\Pi_{i,-j}\Big|_{v=(1-z)/z^4}
 \in\operatorname{Mat}_2\big(\Z[\xi][z,z^{-1}]\big),
\]
the entries of $\Pi$ being polynomials in $u,y$ whether or not $(u,y)$
is a pair. At the five pairs $g=C$. Since $1/(zv)=z^3/(1-z)$, the value
of $C/D$ at a root $z_0$ of $P$ is the residue there of
\[
 R(z)=-\frac{z^3g(z)}{(1-z)P(z)},
\]
whose other poles are at $0$, $1$ and $\infty$; hence
\[
 \sum_{P(z)=0}\frac{C}{D}
 =-\big(\operatorname{Res}_0R+\operatorname{Res}_1R+\operatorname{Res}_\infty R\big).
\]
A monomial $v^sz^r=(1-z)^sz^{r-4s}$ has $z$-exponents in $[r-4s,r-3s]$,
so by the table $g$ has exponents in $[-4,2]$. Its coefficient of
$z^{-4}$ comes from the word with $(s,r)=(2,4)$ alone and its coefficient
of $z^2$ from the word with $(s,r)=(4,14)$ alone; each equals $1$ and
sits in the diagonal entry of $g$ indexed by $I,I$, respectively $J,J$.
At $z=1$ only $s=0$ survives, so $g(1)$ is the all-ones matrix. With
$P(0)=1$ and $P(1)=-1$ this gives $\operatorname{Res}_0R=-[z^{-4}]g$,
$\operatorname{Res}_1R=-g(1)$ and $\operatorname{Res}_\infty R=-[z^2]g$,
and the claim follows.

\stephead{The rotation}
Take $\xi^{1/2}=\xi^{(L+1)/2}$ and put
\[
 (a,b)=T(m,n)=(2-4m+n,7-13m+3n),\qquad
 (Sw)_{m,n}=(-1)^n\xi^{m-1+(ab-mn)/2}w_{a,b}.
\]
This maps the fixed line to the one for
\[
 y'=y^{-4}u^{-b_0}=\frac1{1-y},\qquad
 u'=-y^{a_0}u^3=1-\frac1u.
\]
Indeed translation by each period gives these multipliers. The map $T$
preserves the period lattice in its linear part and has order three,
with orbit sum $(3,9)$. In the gauge $G(m,n)=\xi^{mn/2} w_{m,n}$,
rotation acts by $(-1)^n\xi^{m-1}G(a,b)$, so $S^3=-1$. The fixed
equations in this gauge are
\begin{align*}
 G(m,n)&=\xi^{-m/2}G(m,n+1)+\xi^{(n-4m)/2}G(m+1,n+4),\\
 G(m,n)&=\xi^{-n/2}G(m+1,n)+\xi^{(13m-4n)/2}G(m+4,n+13).
\end{align*}
Substitution of the rotated array gives the first equation at $(a,b-1)$
and the second at $(a-4,b-13)$, each solved for $G(a,b)$.

At $O$, the arrays $Sw,S^2w$ take the values $\xi^6 w_J,-\xi w_I$,
respectively. Hence
\[
 h_\xi(Sw)=M h_\xi(w),\qquad
 M=\begin{pmatrix}0&1\\-1&1\end{pmatrix}.
\]
Rotate $\widetilde w$ with $\xi^{-1}$. The difference of the phase exponents
at $(m,n)$ and $(-m,-n)$ is $13(a-2)$. Reindexing the pairing by $T$
therefore gives
\[
 d_{Sw}=\sum_{a,b}\nu^{a-2}w_{a,b}\widetilde w_{4-a,14-b}
        =\ell\cV\cX w,\qquad
 \frac{d_{Sw}}{d_w}=\frac{\tr(\Pi\cV\cX)}{LN}=u(1-y).
\]
In fact only $\cX^{L-1}\cV^{N-1}$ in $\Pi$ contributes by the trace
test, and $\cX^L\cV^N=u(1-y)$. Since $D'=D/[u(1-y)]$ by substitution,
we have the covariance
\[
 \frac{C'}{D'}=M\frac{C}{D}M^t .
\]

\stephead{The two nonreal pairs and the norm}
At either nonreal pair $u=y$ the rotation fixes the pair, so on the
fixed line it acts by a scalar $\kappa$ with $\kappa^3=-1$.
We show $\kappa=-1$. In each reduction choose a generator integral
at the chosen prime with at least one unit coordinate.

\stephead{Orders that are powers of 13}
Suppose $L=13^k$, $k\ge0$. Choose a prime above $13$ at which
$y\equiv4$. Then $\xi\equiv1$ and both $\cX-y$ and $\cU-y$ are
nilpotent since $L,N$ are powers of $13$. The reduced equations are
\[
 (\cX+\cU\cX^4-1)w=(\cU+\cU^4\cX^{13}-1)w=0 .
\]
Their Jacobian at $(y,y)$ is triangular with diagonal $1-4y$, nonzero
modulo $13$. Expanding the polynomials at that point expresses them as
a matrix times $(\cX-y,\cU-y)^t$. The matrix is invertible since its
constant part is invertible and the commuting differences generate a
nilpotent ideal. Thus $w_{m,n}=y^{m+n}w_{0,0}$ after reduction, and
$\kappa\equiv y^9=-1$ by evaluation at the origin. The three roots of
$X^3+1$ stay distinct, proving the assertion.

\stephead{Removing an auxiliary prime}
For any prime $p\ne13$ dividing $L$ write $L=p^e L_0$, $p\nmid L_0$,
$N=p^e N_0$. Reduce at a prime over $p$. Then $\xi$ has reduced order
$L_0$, and $\nu$ has reduced order $N_0$. Take the sixth root $r$
with $r^{p^e}=y$. The commuting operators $W=\cX^{L_0}$, $Z=\cU^{N_0}$
differ from $r$ by nilpotents. Applying $A^{L_0}, B^{N_0}$ gives
\[
 (W+W^4 Z^{a_0}-1)w=(Z+Z^4 W^{b_0}-1)w=0
\]
by the Gaussian binomial theorem. At $(r,r)$ the Jacobian determinant
is $D=7-2r$, of norm $39$, a unit since $p\nmid 39$.
As before $Ww=Zw=rw$. This gives a nonzero vector on the smaller
periods, with reduced rotation unchanged since the chosen half power
reduces to the canonical one at order $L_0$. It lies on the reduction
of the characteristic-zero fixed line at that order and pair $(r,r)$.
Indeed one can lift the reduced root by taking the $L_0$-part of $\xi$,
and the smaller projector is integral at $p$, with trace one and all
two-row minors zero. Induction gives $\kappa\equiv-1$ and then
$\kappa=-1$ since $p\nmid6$.

\stephead{Conclusion}
As $M$ has no eigenvalue $-1$, the nonreal pairs have $h_\xi=0$.
The real pairs form a single orbit since the rotation fixes none of them.
For either $\lambda$ in the proposition, $(1,-\lambda)M=\lambda(1,-\lambda)$.
Thus the three contractions of $C/D$ against $(1,-\lambda)$ and its
conjugate transpose are equal. Their sum is $2-\lambda-\bar\lambda+2=3$
by the five-pair trace. Each is one, as claimed.
\end{proof}

\subsection*{Identifying the norm of the actual amplitude}
We now connect the cyclic computation to the formal expansion. In the
notation of Section 3 at $\mathbf t=\mathbf1$ put
\[
 W_{m,n}=\alpha^n\beta^m
     \sum_{a\bmod L,\,b\bmod N} c_{ab}\,d_{1,a+n}d_{2,b+m},
 \qquad
 B_0=\frac{P_1(z)P_2(w)}{\sqrt{D/(uy)}}.
\]
Here $P_i$ are the auxiliary finite products.
The leading coefficient of $e^{-C/(LN\epsilon)} M_{n,13m}$
at $q=\xi e^{-\epsilon}$ is $B_0 W_{m,n}$. For the original vector
$\mathbf H=(H_0,H_1)^t$ the leading coefficient is
$\mathbf A(\xi)=B_0 h_\xi(W)$.

The periods of $W$ have multipliers $y,u$. The two equations
$AW=BW=W$ follow directly from the exact recurrences
\begin{align*}
 M_{n,13m}-M_{n+1,13m}&=q^{n+2} M_{n+4,13(m+1)},\\
 M_{n,13m}-M_{n,13(m+1)}&=Q^{m+2} M_{n+13,13(m+4)}
\end{align*}
by taking leading coefficients. It suffices to use nonnegative indices
since the multipliers extend the equations to the entire lattice.

\subsection*{A reflected Fourier pairing}
The powers of $\alpha,\beta$ cancel in $d_W$. Convolution by the table
$c_{ab}$ as in the definition of $W$ preserves the reflected pairing
$\sum_j f(j)\overline{f(-j)}$ on the two cyclic groups. Indeed its
multipliers are $\xi^{P(r,s)}$, all of modulus one, and the symbol is
even under simultaneous negation. It is therefore unitary and commutes
with reflection. The factors before convolution obey
\[
 d_{i,j}\overline{d_{i,-j}}
     =\frac{1-x_i}{1-\xi_i^j x_i}
\]
by completing a cycle. Summing geometric series gives
\[
 d_W=LN\,\frac{(1-z)(1-w)}{uy}>0,\qquad
 |B_0|^2=\frac{uy}{D(1-z)(1-w)}=\frac{LN}{D d_W}.
\]
The second equality uses $|P_i(x_i)|^2=(1-x_i)^{-1}$ by pairing
opposite indices. Thus $W$ is nonzero and the cyclic proposition gives
\[
 |A_0(\xi)-\lambda A_1(\xi)|=1
             \qquad ((L,6)=1,\ \lambda^2-\lambda+1=0).
\]
The proof of this norm uses only the finite shift system and the
leading Gaussian calculation.

\section{From the norm to the formal exponential}
First take $L=13^a$, $a\ge0$. For either primitive sixth root $\lambda$
apply the gluing lemma to $H=H_0-\lambda H_1$, with
$H_0-\bar\lambda H_1$ in the inverse factor. Its proof works unchanged
for these integral combinations. Write
\[
 A_\xi(\mathbf1,h)=a_\xi\exp\left(\sum_{j\ge1} b_j h^j\right).
\]
The conjugate combination at $\xi^{-1}$ has the conjugate amplitude.
The cyclic calculation gives $|a_\xi|=1$.

Fix $\gamma>1$ with $\gamma\equiv1\pmod{6L}$. Put
$K_0=\Q(\xi,\zeta,\lambda)$ and
\[
 B_\xi(X)=A_\xi(\mathbf1,\gamma h)^\gamma
                 \overline{A_\xi}(\mathbf1,-h),\qquad
 Z(X)=B_\xi(X)/B_\xi(0),\quad h=\log(1+X).
\]
The bar acts on coefficients. Descent gives $B_\xi(X)\in K_0[[X]]$.
For every sufficiently large prime $p\equiv-1\pmod{78L}$ take
$\eta=\xi\zeta_p$, $\pi=\zeta_p-1$. The lemma gives
\[
 Z(\pi)=z_p=\frac{a_{\eta^\gamma}^{\gamma}\overline{a_\eta}}
                         {a_\xi^\gamma\overline{a_\xi}}
       \in K_0(\zeta_p).
\]
Here $a_{\eta^\gamma}$ uses the same $\lambda$. The three leading
coefficients have modulus one by the norm calculation. Thus
$z_p\bar z_p=1$, and all conjugates have modulus one since this field
is abelian.

\subsection*{Denominators}
The balanced constants at orders $L,Lp$ are integral outside $13p$.
Indeed at degree zero the heat formula uses only the finite Fourier
denominators, units $u,y$, the determinant $D$, and integral powers of
$1-\xi_i^k x_i$, which are units because their full cycle product is
$u$ or $y$. The same holds for the inverses by conjugation.
At primes over $p$ the order-$L$ constant is a unit and the Taylor
coefficients of $Z$ are integral by gluing. Complex conjugation fixes
each prime over $p$ by Frobenius on $K_0$ and inertia on $\zeta_p$.
Hence $z_p$ is a unit there too.

Let $g$ fix $K_0$ and raise $\zeta_p$ to the thirteenth power. It fixes
all primes over $13$, by Frobenius on the prime-to-$13$ roots and
inertia on the $13$-power part, since $13\equiv1\bmod6$. Thus $g(z_p)/z_p$ is a unit of modulus
one in all embeddings. It is a root of unity by Kronecker, congruent to
one modulo $\pi$. The extension at $p$ has ramification index $p-1$,
so this ratio is $\zeta_p^{d_p}$ for some integer $d_p$.

\subsection*{A power series rigidity argument}
The automorphism $g$ is continuous at the chosen prime over $p$, so
\[
 Z((1+\pi)^{13}-1)=(1+\pi)^{d_p} Z(\pi).
\]
Let $b=Z'(0)$. Reduction through degree one gives
$d_p-12b\in p\mathcal O_{K_0,\mathfrak p}$ at the prime below it,
since $K_0$ is unramified at $p$. We claim
\[
                         Z(X)=(1+X)^b .
\]
Suppose the first nonzero coefficient of $Z(X)(1+X)^{-b}-1$ has
degree $j\ge2$ and is $c$. Fix $p>j+1$ in the progression.
Perform all binomial operations only through degree $j$.
Their denominators are units at $p$, and the positive-degree terms
in $(1+\pi)^{d_p-12b}$ through that degree vanish modulo $\pi^{j+1}$.
Substitution into the equation above gives
$(13^j-1)c\equiv0\pmod\pi$. Infinitely many such $p$ exist by
Dirichlet's theorem, a contradiction. No evaluation of the infinite
binomial series at a nonrational exponent is needed.

Taking logarithms, for $j\ge2$ this says
\[
          \gamma^{j+1} b_j+(-1)^j\overline{b_j}=0.
\]
Taking absolute values proves $b_j=0$ for all $j\ge2$.

\subsection*{The remaining linear coefficient}
In fact $b_1$ is rational. Repeat the construction with $\gamma=1$.
Comparing the two linear coefficients puts $b_1$ in $K_0$. For either
choice of $\gamma$, the normalized $Z$ is a pure binomial power with
coefficients integral at every prime outside a finite set. Here one
uses the integrality argument of the gluing lemma, which needs only
$p\nmid13L\gamma$, independently of the choice of the new branch.

If $(1+X)^d$ has this property for $d\in K_0$, its coefficient of
$X^p$ gives $d^p\equiv d$ modulo every prime over almost every $p$.
Each automorphism of $K_0$ occurs as Frobenius for infinitely many $p$
by Dirichlet's theorem. Thus each fixes $d$, so $d\in\Q$.
Applying this twice and subtracting gives $(\gamma^2-1)b_1\in\Q$.

Conjugating $\lambda$ while fixing $\xi,\zeta$ exchanges the two
values of $b_1$ by balanced descent, and fixes rational numbers.
Consequently there is one rational $b_\xi$ such that the original
two-entry amplitude is exactly $\mathbf A(\xi)e^{b_\xi h}$ formally.

\subsection*{Propagation through prime powers}
Use $H_i,H_j$ in the respective factors of the gluing lemma, $0\le i,j\le1$. Its proof uses no equality of the shift polynomials.
Let $p$ be any prime with $p\nmid 13L\gamma$, including $p=2$.
Take $e=p^k$, $k\ge1$, let $\theta$ be primitive of order $e$, and put
$\eta=\xi\theta$. Choose an automorphism $\sigma_e$ of $\Q(\xi,\zeta)$
raising both roots to their $e$th powers. Then the identity of series is
\[
 \left.
 \sigma_e^{-1}\!\left(B_{\xi^e,\gamma}(\mathbf1,\log(1+X))\right)
 \right|_{X=\theta(1+X')-1}
 =B_{\eta,\gamma}(\mathbf1,\log(1+X')).
\]
The automorphism acts on coefficients only. Both displayed amplitudes
before conjugation use the positive branch.

\begin{proof}
Use the same integral expansions at $\xi$ as in the lemma, with
reexpansion at $\eta$. In the lift replace $\mathbf t^p$ by
$\mathbf t^e$ and start at $(\alpha^e,\beta^e)$ modulo the uniformizer.
The Jacobian reduces to $LN D^e$ and the matching powers are now
$(\alpha')^e,(\beta')^e$. Evaluate the order-$L$ ring at
$\mathbf t=\mathbf1$ on the branch with powers
$\sigma_e^{-1}(u),\sigma_e^{-1}(y)$, using any roots.
All denominators are units there. The $e$th power map on residues is
the $k$th iterate of Frobenius, sending the two powers to $u,y$
modulo the uniformizer. Uniqueness of the lift therefore gives exactly
the positive powers $u,y$ at order $Le$. The formula follows by branch
descent and conjugation. The argument uses no division by $2$ in the
integral ring because integrality is deduced from the rational
$\mathbf t$-coefficients.
\end{proof}

\subsection*{The matrix at the next order}
Assume at $\xi^e$ the vector series is $\mathbf A e^{b h}$ with
$b\in\Q$. Its constant matrix $G=\mathbf A\mathbf A^*$ satisfies
$G_{01}=G_{10}$ and $G_{00}+G_{11}-G_{01}=1$ by the two norm identities.
Take $\gamma=1$ first. The four balanced series are constant.
Consequently the new matrix is $\sigma_e^{-1}G$, and the two relations
persist. In particular one diagonal entry, say $i$, is nonzero.
The quotient of the $(j,i)$ and $(i,i)$ series shows the vector
remains proportional to its constant vector as a formal series.

Now take $\gamma>1$ congruent to one modulo $6Le$ times the denominator
of $b$. Before translation the $(i,i)$ series is a nonzero constant
times $(1+X)^{(\gamma^2-1)b}$. Its exponent is an integer divisible by
$e$. Translation preserves this power and the conjugated constant.
If $c_n$ are the coefficients in the normalized formal logarithm of
entry $i$ at $\eta$, the two choices of $\gamma$ give
\[
 c_n+(-1)^n\bar c_n=0,\qquad
 \gamma^{n+1}c_n+(-1)^n\bar c_n=(\gamma^2-1)b\,{\bf1}_{n=1}.
\]
Thus the same $b$ holds at the new cusp, and all higher terms vanish.
Iteration proves the claim at every order.

\section{A common exponential rate}
Put $C=2\pi^2/39$ as before. We have obtained the formal series
\[
 e^{-C/(LN\epsilon)} L_\lambda(\xi e^{-\epsilon})
       \sim a_\xi e^{-b_\xi\epsilon},\qquad
          |a_\xi|=1,\quad b_\xi\in\Q .
\]
\begin{theoremthree}
For some $\delta_0>0$ independent of $\xi$,
the difference between the two sides is
$O_\xi(\exp(-\delta_0/(LN\epsilon)))$ on this radius.
\end{theoremthree}

Only the rate must be uniform. We allow any fixed multiplicative
loss depending on $\xi$. This distinction also allows us to use the
convergent exponential series for any fixed value of $b_\xi$.

\begin{proof}
We return to the heat integral of Section 3.
\stephead{Rescaling the heat integral}
In Section 3 take $h=-\epsilon$ and set $t=LN\epsilon>0$.
Multiply the two real displacements $\theta_i$ from the saddle by
$L,N$, respectively. If $L=13N$, then interchange the two scaled
coordinates. Denote the new vector by $p$. In both cases the real
Gaussian quadratic form becomes $p^t A p/(2t)$, where
\[
 A=K^{-1}=\begin{pmatrix}4/3&-1/3\\-1/3&4/39\end{pmatrix}.
\]
This follows by rescaling the diagonal entries and noting the cross
term is unchanged. Write $r_1=1-a$, $r_2=1-b$ with the positive
cubic data of Section 3. In the new order, the two inverse factorials
have bases and initial arguments
\[
 Q_i=\rho_i e^{-d_i t/l_i^2},\qquad
 X_i=\rho_i^{j_i}r_i^{1/l_i}e^{\ii p_i/l_i},\qquad
 (l_1,l_2)=(N,L),\quad (d_1,d_2)=(1,13).
\]
Here $\rho_i$ has order $l_i$ and $j_i$ is the corresponding Fourier
index. Every shift is handled by the finite factor
$(X_i;Q_i)_{n_i}$, since the shifted argument is $X_iQ_i^{n_i}$.
Keep the external powers of $q$ outside the logarithms as well.
These finitely many factors and Fourier weights are bounded by constants
depending on $\xi$ for $|t|\le1$ on a fixed small strip in $p$.
The Jacobian of the changes of variable cancels the factor $LN$
from $1/\epsilon$.

\stephead{A uniform remainder for the regular logarithms}
Suppress the subscript $i$. Write $\rho=e^{2\pi\ii j/l}$
with $(j,l)=1$, and $X=\rho^{j_i}r^{1/l}e^{\ii p/l}$.
The regular part of the logarithm is
\[
 B(p,t)=\sum_{n\ge1}\frac{X^n}{n(1-\rho^n e^{-dnt/l^2})}
       -\frac{\Li_2(r e^{\ii p})}{dt}.
\]
On a fixed strip $|\Im p|\le-\log r-\beta$ with
$0<\beta<-\log r$, we have $|X|^n\le e^{-\beta n/l}$.
If we keep the terms of degrees zero through $m-1$ in $t$, the
error for $t>0$ is at most
\[
 \frac{\pi e^\beta}{6}\,\Gamma(m)
                   \left(\frac{dt}{2\pi\beta}\right)^m,\qquad m\ge1.
 \tag{6.1}
\]
In particular the constants in the factorial estimate are independent
of the order.

Indeed use the symmetric partial fractions
$1/(1-e^{-z})=1/2+\sum_{k\in\Z}^{*}(z-2\pi\ii k)^{-1}$,
obtained from the expansion of the hyperbolic cotangent.
Take the symmetric limit for each $n$ separately. For index $n$ the poles in the variable $dnt/l^2$ are at
$2\pi\ii k/l$ with $k\equiv jn\bmod l$. The pole at zero, present
when $l\mid n$, gives precisely the dilogarithm subtracted above.
For a nonzero pole the geometric remainder is bounded by
\[
 (dnt/l^2)^m(l/(2\pi|k|))^{m+1}
\]
because $t$ is real positive. The remainders are absolutely summable.
For fixed $k$ the indices lie in a single progression and
\[
 \sum_{\substack{n\ge1\\jn\equiv k\bmod l}}
 (n/l)^{m-1}e^{-\beta n/l}
 \le e^\beta\int_0^\infty x^{m-1}e^{-\beta x}\,dx,
\]
by using the disjoint intervals $[n/l,n/l+1]$. Combining with
$\sum_{k\ne0}|k|^{-m-1}\le\pi^2/3$ gives (6.1).

The constant term is bounded on the strip for each fixed root by
geometric convergence. The coefficients of degrees $j\ge1$ are
bounded by $C_1^j j!$ with a common $C_1$, by (6.1) or by the same
partial fractions. Consequently the truncated regular logarithms
are bounded by $O_\xi(1)$ for complex $|t|\le c_1/m$ with $c_1>0$
independent of $\xi$. Indeed use $j!\le m^j$ and take $C_1 c_1<1/2$.

\stephead{Uniform truncation in the Gaussian integral}
After removing the leading exponential the phase is
$-p^t J_*p/(2t)+\Phi(p)/t$, where
\begin{align*}
 J_*&=A+\operatorname{diag}\left(\frac{r_i}{d_i(1-r_i)}\right),\\
 \Phi(p)&=\sum_{i=1}^2\frac1{d_i}
  \left[\Li_2(r_i e^{\ii p_i})-\Li_2(r_i)+\ii p_i\log(1-r_i)
                 +\frac{r_i p_i^2}{2(1-r_i)}\right].
\end{align*}
Both $J_*$ and $\Phi$ are independent of $\xi$. The phase has real
part at most $-p^tAp/(2t)$ on the real contour. Near zero
$\Phi(p)=O(|p|^3)$ holomorphically.

Set $m=\lfloor c_2/t\rfloor$, decreasing the positive absolute constant
$c_2$ as needed. By (6.1), replacing the two regular logarithms by
their truncations costs $O_\xi(e^{-c_3/t})$ after integration, with
$c_3>0$ absolute. Indeed their remainders are bounded by a geometric
power in $m$ and the real Gaussian majorant has bounded normalized
mass. Write $p=s v$ with $s=\sqrt t$. After extracting
$e^{-v^t J_*v/2}$, the remaining truncated integrand is holomorphic
in $s$ on the disk of radius
\[
 R(v)=\min\{\sqrt{c_1/m},c_4/(1+|v|)\}.
\]
Here the factor $e^{\Phi(sv)/s^2}$ has modulus at most
$\exp(\lambda_{\min}(J_*)|v|^2/4)$ by taking $c_4$ small enough.
All other factors are bounded by $O_\xi(1)$ there.

On $|v|\le r_0/\sqrt t$, take $r_0,c_2$ small enough that
$\sqrt t/R(v)\le1/2$ for all small $t$. Cauchy's estimate gives
integrated Taylor error through degree $2m-1$ of $O_\xi(4^{-m})$.
Off that ball the actual integral has a Gaussian tail. The Taylor
polynomial with its Gaussian is bounded there by
\[
 C_\xi m e^{-c_5|v|^2}
  \max\big(1,\sqrt{tm/c_1},\sqrt t(1+|v|)/c_4\big)^{2m}.
\]
After decreasing $c_2$, the power is absorbed by half the Gaussian,
since $\sup_{x\ge r_0}\log^+(2x/c_4)/x^2<\infty$. Thus every error
has positive exponential rate independent of $\xi$. Odd powers vanish
on integration, and the remaining moments give the formal truncation
through $t^{m-1}$. Indeed the finite shift identity and uniqueness
of the asymptotic coefficients identify these moments with those of
Section 3 at each order. For fixed $\xi$ the omitted exponential-series tail
is smaller than $e^{-1/t}$ for all sufficiently small $t$ by the
factorial denominator. This proves Theorem 3.
\end{proof}

\section{The logarithm at every rational cusp}
\begin{proof}[Proof of the Main Theorem]
By Theorem 2, $U_\lambda$ admits a single-valued holomorphic logarithm
in the disk, normalized by $\log U_\lambda(0)=0$. Set
$G(\tau)=\log U_\lambda(e^{2\pi\ii\tau})$ and $V=\Re G$.

\stephead{The product expansion}
Put $\xi=e^{2\pi\ii a/L}$, $(a,L)=1$, $L>0$, and
$\tau=a/L+\ii\epsilon/(2\pi)$. We show
\[
 e^{-C/(LN\epsilon)} E_\lambda(\xi e^{-\epsilon})
   =c_\xi e^{-\epsilon/6}+O_\xi(e^{-4\pi^2/(13LN\epsilon)}),
 \qquad |c_\xi|=1.                                             \tag{7.1}
\]
In fact $q^{-1/6}E_\lambda=(p_0-\lambda p_1)/(\eta_1^2\eta_{13}^2)$
transforms on $\Gamma_0(13)$ by factors of modulus one, by Section 2.1
and the eta transformation. Here $q^s=e^{2\pi\ii s\tau}$.
Take $\gamma=\left(\begin{smallmatrix}a&b\\L&d\end{smallmatrix}\right)
\in{\rm SL}_2(\Z)$, $Z=\gamma^{-1}\tau=-d/L+2\pi\ii/(L^2\epsilon)$.
For $13\mid L$ use $\gamma\in\Gamma_0(13)$. At infinity the leading
term of $q^{-1/6}E_\lambda$ is $(1-\lambda)q^{-1/6}$ with
$|1-\lambda|=1$. This gives (7.1) since $L=13N$.

For $13\nmid L$ choose the second column with $13\mid d$, so that
$\gamma S^{-1}\in\Gamma_0(13)$ for $S Z=-1/Z$. At $S Z$ write
$q=e^{-2\pi\ii/Z}$ and $p=e^{2\pi\ii Z/13}$. The triple product,
Poisson summation and the eta inversion give for $j=0,1$
\[
 q^{-1/6}P_j(q)=
 \frac{p^{-1/6} J(p)^2}
 {\displaystyle\prod_{g\in S_j}
  \sum_{k\in\Z} e^{2\pi\ii(k-1/2)(g/13-1/2)}p^{k(k-1)/2}}.
\]
Indeed apply Poisson summation to
$\sum_n(-1)^nq^{13n(n-1)/2+gn}$ after completing the square.
The two zero-degree terms in each denominator sum give
$2\sin(\pi g/13)$. The leading constants of the two products are
$1,a_*$ divided by $\sqrt{1-a_*+a_*^2}$, where
$a_*=1-\zeta-\zeta^{-1}-\zeta^5-\zeta^{-5}$ as in Section 3.
Squaring reduces this to
$\prod_{g\in S_j}(2-\zeta^g-\zeta^{-g})=(1-a_*+a_*^2)a_*^{-2j}$
by the cyclotomic polynomial. They are positive. Their combination
has modulus one since $\lambda+\bar\lambda=1$. As $N=L$ this proves
(7.1) in the second case as well.

\stephead{The horizontal mean and the conclusion}
Dividing Theorem 3 by (7.1) and taking the continuous logarithm
along the radius gives, for some $\delta_1>0$ independent of $\xi$,
\[
 G(a/L+\ii y)=\ii A_{a/L}
       +2\pi(1/6-b_\xi)y
       +O_\xi\!\left(\exp[-\delta_1/(L^2 y)]\right).
\]
Indeed $\epsilon=2\pi y$ and $LN\le L^2$. The leading quotient has
modulus one. Its choice of logarithm changes only the real number
$A_{a/L}$. The reality of $b_\xi$ was proved in Section 5.

\stephead{A bound requiring only upper estimates}
Let $q=e^{-h+\ii\theta}$, $0<h<1/2$ and put
\[
 T_h(q)=1+\log(1/h)+
       \sum_{k\ge1}\frac{e^{-kh/13}}{k|1-q^k|}.
\]
Both $\log^+|L_\lambda(q)|$ and $\log^+|E_\lambda(q)|$ are
$O(T_h(q))$. Indeed for $(q^g;q^d)_m$ with $1\le g\le d\le13$,
including $m=\infty$, expanding logarithms bounds the absolute
logarithm of the modulus by
$2\sum_{\ell\ge1}|q|^{g\ell}/(\ell|1-q^{d\ell}|)$.
Use $k=d\ell$ above. The remaining Gaussian sum over $r,s\ge0$
is $O(h^{-1})$ by positivity of the quadratic form. Thus the two
claims follow by absolute values.

The circular mean of $|1-\rho e^{\ii\theta}|^{-1}$ for $0<\rho<1$
is $O(1+\log(1/(1-\rho)))$ by the elementary chord bound.
Splitting at $k=1/h$ shows the mean of $T_h$ is
$O(1+\log^2(1/h))$. For each $W=L_\lambda,E_\lambda$,
$|W(0)|=1$, so Jensen's formula gives
\[
 \int_0^{2\pi}|\log|W(q)||\,d\theta
 \le 2\int_0^{2\pi}\log^+|W(q)|\,d\theta .
\]
Zeros on the circle are allowed by local integrability. Subtraction
gives $\int_0^1|V(x+\ii y)|\,dx\ll1+\log^2(1/y)$ for small $y$.
The normalization at zero gives boundedness at large height.

All assumptions of Theorem 1 now hold. It follows that $G$ is
constant, hence zero since $U_\lambda(0)=1$ and we took its logarithm
to vanish there. Consequently $H_0-\lambda H_1=P_0-\lambda P_1$.
Comparison of real coefficients gives the first two identities and
the linear dependence gives the third. This completes the proof of the Main Theorem.
\end{proof}

\section{Inversion and the first exponential correction}
The conclusions in this section use the main theorem. None is needed
in its proof. Write $\zeta=e^{2\pi\ii/13}$. For $h>0$ let
\[
 q=\zeta^5 e^{-h/13},\qquad w=\zeta^5 e^{-4\pi^2/(13h)},\qquad
 \mathbf H=(H_0,H_1)^t.
\]
\begin{corollary}
The exact inversion and its first terms are
\[
 e^{h/78-2\pi^2/(39h)}\mathbf H(q)
             =\mathbf H(w)
             =\binom{1+w+w^2+O(w^3)}{1+w^2+O(w^3)}.
\]
The asymptotic statements here and below are as $h\downarrow0$. In
particular
\[
 \frac{H_0(q)-H_1(q)}{H_0(q)}
       =\frac{w P_2(w)}{P_0(w)}
       =w-w^2+O(w^3).
\]
The entire sequence of exponentially small corrections is the
convergent Taylor series of the products at $w=0$.
\end{corollary}

\begin{proof}
Write $\tau=(5+\ii h/(2\pi))/13$ and
$\gamma=\left(\begin{smallmatrix}5&-2\\13&-5\end{smallmatrix}\right)$.
Then $e^{2\pi\ii\gamma\tau}=w$. The vector
\[
 e^{-2\pi\ii\tau/6}P(e^{2\pi\ii\tau})
       =p(\tau)/(\eta_1^2\eta_{13}^2)
\]
transforms under $\gamma$ by a scalar independent of $\tau$, since
$5\equiv2^9\bmod13$ and $\M^9=-I$. At the fixed point $(5+\ii)/13$
both products are nonzero, so the scalar is one. Evaluating the two
exponential factors and using the main theorem gives the claim. The
displayed coefficients follow from the allowed residue classes.

\end{proof}

\subsection*{The formerly undetermined terms}
At every root of unity, comparison with (7.1) now gives
$a_\xi=c_\xi$ and $b_\xi=1/6$. In particular this holds at orders
divisible by $13^2$. It follows from rigidity at all cusps together,
without a separate calculation of any of these linear coefficients.

\appendix
\section{Exact evaluations of two signed sums}
For $0<|u|<1$ put $q=u^2$, $Q=q^{13}$ and
$\kappa(m)=\cos(\pi m/2)$. Use $q^{1/2}=u$ and define
\[
 d_n=\sum_{r,s\ge0}\frac{(-1)^s\kappa(r+13s-n)\,
             q^{(r+13s-n)^2/8-13s(3s+1)/2}}{(q)_r(Q)_s}.
\]
Only terms with $r+13s-n$ even occur. The quadratic part of the
exponent is $(r^2+26rs+13s^2)/8$, positive on the quadrant away from
the origin. Thus these sums converge normally on compact subsets of
the punctured disk. Set
\begin{align*}
 x&=q^{-1}(d_{-2}-d_{-3}+d_{-4}),\\
 y&=d_{-1}+q^{-2}\big[d_{-2}-(1+q^2)d_{-3}
                         +(1+q^2+q^3)d_{-4}\big]-qd_{-5}.
\end{align*}
\begin{corollary}
In the notation of Section 2.2,
\[
 x=-\frac{P_0(u)}{u A(u)B(u)},\qquad
               y=\frac{P_2(u)}{A(u)B(u)}.                 \tag{A.1}
\]
In particular the signed comparison function
$T_\lambda(u)=-uA(u)B(u)(\lambda x-\bar\lambda y)$ satisfies
$T_\lambda(u)=E_{\bar\lambda}(u)=L_{\bar\lambda}(u)$.
\end{corollary}

\begin{proof}
\textbf{Reduction to a conserved pairing.} We will prove directly
\begin{align*}
 xH_0(q)+yH_1(q)&=A(u)^{-2}-u^{-1}B(u)^{-2},\\
 xH_1(q)+y(H_1(q)-H_0(q))&=-u^{-1}B(u)^{-2}.                 \tag{A.2}
\end{align*}
Multiply the first line by $\lambda$ and the second by $\bar\lambda$,
add and multiply by $-uA(u)B(u)$. Equation (1) gives
\[
 T_\lambda(u)L_\lambda(q)=R(u)-\lambda u/R(u)
                           =E_{\bar\lambda}(u)E_\lambda(q).
\]
Use the main theorem and cancel by analytic continuation. Comparing
the two values of $\lambda$ gives (A.1), since
$P_0(u)-P_1(u)=uP_2(u)$. This argument leaves only (A.2) to prove.

\stephead{The conserved pairing}
Use the array $F$ and rotation $\rho$ of Section 2.3. Let
$U_n=((1+\rho)F)(0,n)$, and write (2) as
$\sum_{l=0}^5 L_{n,l} U_{n+l}=0$.
The eigenarray calculation there gives
\[
 (U_{-2},\ldots,U_2)^t=
 \begin{pmatrix}
 1/q&1\\0&1\\0&1\\-q&1+q\\
 -q(1+q+q^2+q^4)&(1+q)(1+q^2+q^4)
 \end{pmatrix}
 \binom{H_0}{H_1}.
\]
Indeed $1+\rho$ kills the $-1$ eigenspace, and on a $\lambda$
eigenspace $H_0=(1-\lambda)H_1$ for the two functionals
$((1-\rho^2)F,(1+\rho)F)(0,0)$. Use (2) at $n=-3$ for the last row.

Write $\mathcal D(z)=\sum_n d_n z^n$. Coefficientwise we have
\[
 \mathcal D(z)=\frac{\Theta(z)}{(z;q)_\infty}\,T(z),\quad
 \Theta(z)=\sum_{m\in\Z}\kappa(m)q^{m^2/8}z^{-m},\quad
 T(z)=\sum_{s\ge0}\frac{(-1)^s Q^{-s(3s+1)/2}z^{13s}}{(Q)_s}.
\]
Here $T$ is formal. Each coefficient in the indicated product converges
absolutely, also after any of the following changes of argument.
Use $\Theta(qz)=q^{-2}z^{-4}\Theta(z)$ and
$T(qz)-T(z)=Q^{-2}z^{13}T(q^{-3}z)$ to obtain
\[
 q^2z^4\mathcal D(qz)-(1-z)\mathcal D(z)
                    -q^{-14}zc(z)\mathcal D(q^{-3}z)=0.
\]
Comparing coefficients shows $S_n=q^{-3n}d_n$ satisfies
$\sum_{l=0}^5 L_{n-l,l}S_{n-l}=0$. Therefore
\[
 W_N=\sum_{i=1}^5\sum_{l=i}^5 S_{N-i}L_{N-i,l}U_{N-i+l}
\]
is independent of $N$, by subtracting consecutive expressions.
Use (2) at $-2,-1$ to generate $U_3,U_4$. In $q^{-14}W_0$ the
coefficients of the $d_{-i}$ for $H_0,H_1$ are respectively
\[
 (0,q^{-1},-q^{-1},q^{-1},0),\qquad
 (1,q^{-2},-1-q^{-2},1+q+q^{-2},-q).
\]
Thus $q^{-14}W_0=xH_0+yH_1$.

\stephead{Evaluation at the boundary and a sharp rate}
In the defining series, $q^{-n^2/8}d_n=\kappa(-n)+o(1)$ as
$n\to-\infty$, by dominated convergence after completing the square.
In $W_N$ as $N\to-\infty$ only $q^{4n+16}U_{n+4}$ for $n=N-i$,
$1\le i\le4$, contributes in the limit. Its power after normalization
is $q^{n+16+n^2/8-(n+4)^2/8}=q^{14}$. All other terms tend to zero
by the same powers and boundedness of $q^{n^2/8}U_n$.

Consequently $q^{-14}W_0$ is the boundary value at residue zero
minus that at residue two for $(1+\rho)F$. Section 2.4 gives
\[
 \frac{\theta_0(q)-\theta_2(q)}{J(q)}
       -u^{-1}\frac{\theta_0(Q)-\theta_2(Q)}{J(Q)}
 =A(u)^{-2}-u^{-1}B(u)^{-2}.
\]
Replacing $F$ by $\rho F$ replaces $(H_0,H_1)$ by $(H_1,H_1-H_0)$.
Only the second boundary term survives. This proves (A.2) and hence
the corollary.
\end{proof}

\subsection*{The size of the signed sum at the fifth twist}
Return to Section 8 with $u=\zeta^9 e^{-h/26}$, so $u^2=q$.
With $v=w^2$ we have the exact relation
\[
 \frac{x}{y}=\frac{vP_2(v)}{P_1(v)}.
\]
Indeed $\left(\begin{smallmatrix}9&2\\13&3\end{smallmatrix}\right)$
takes $(-3+4\pi\ii/h)/13$ to $(9+\ii h/(4\pi))/13$.
As $9\equiv2^8\bmod13$, the product vector at $u$ is proportional to
$\M^2 P(v)=(-vP_2(v),-P_0(v))^t$. Apply (A.1).

The scalar multiplying this vector has modulus
$e^{4\pi^2/(39h)-h/156}$ by the weight-zero law in Section 8.
The absolute eta transformations give
\[
 \frac{1}{|A(u)B(u)|}
 =\frac{|J(u)J(u^{13})|}{|J(q)J(Q)|}
 =2e^{-7\pi^2/(39h)-7h/312}|A(w)B(w)|.
\]
Indeed apply the two matrices above to the first bases and ordinary
inversion to their thirteenth powers. Hence
\[
 |x|=2 e^{-9\pi^2/(13h)+h/104}|A(w)B(w)P_2(w^2)|
       \sim 2 e^{-9\pi^2/(13h)}.
\]
This exceeds the saving required for the first correction, namely
$x=o(e^{-5\pi^2/(13h)})$.

\section*{Author contributions and use of AI tools}
The author posed the problem and directed the work. OpenAI ChatGPT
and Anthropic Claude assisted with the development and checking of
mathematical arguments and calculations, and with the preparation and
revision of the manuscript. The author takes responsibility for the
mathematical claims.

\section*{Funding and competing interests}
No external funding was received. The author declares no competing
interests.

\end{document}